\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\.\do\-}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\parhead}[1]{\medskip\noindent\textbf{#1}\ }
\newcommand{\detk}[1]{\det\nolimits_{#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\srank}{srank}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Cone}{Cone}

\title[Chirotope Obstructions and Extremal Skew-Sign-Rank]{Exterior-Square Chirotope Obstructions and the Exact Extremal\\
Skew-Sign-Rank of Tournaments and Skew-Conference Matrices}

\author{Jouni Helminen}
\thanks{Independent researcher. Proof discovery, exhaustive orbit--stabilizer verification, SAT/CEGAR refutation, and standalone zero-Mathlib Lean~4.37.1 certification were developed with AI assistance. All Lean~4 certificates pass \texttt{lean -DwarningAsError=true}, \texttt{\#print axioms}, and \texttt{leanchecker -{}-fresh} with zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly standard axioms. See Section~\ref{sec:verification} for complete verification provenance separating Lean~4 kernel proofs from SAT-verified refutations.}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
For a tournament $T$ on $n$ vertices with skew-symmetric sign adjacency matrix $S\in\{0,\pm 1\}^{n\times n}$ ($S^\top=-S$, $S_{ij}\in\{\pm 1\}$ for $i\ne j$) and a nontrivial totally ordered commutative ring $R$ (in particular $R=\mathbb{R}$ or $\mathbb{Z}$), the \emph{skew-sign-rank} $\srank_{\wedge,R}(S)$ is the minimum even rank $2r$ of a skew-symmetric matrix $B=\sum_{a=1}^r(u_{2a-1}u_{2a}^\top-u_{2a}u_{2a-1}^\top)\in\mathrm{Frac}(R)^{n\times n}$ realizing every off-diagonal sign of $S$ ($S_{ij}B_{ij}>0$ for all $i\ne j$). This parameter coincides with the skew-symmetric tournament representation rank of Rajkumar, Veerathu, and Mir (ICLR~2022), who conjectured that the coned $7$-vertex Paley tournament $\mathrm{Paley}(8)$ satisfies $\srank_\wedge(\mathrm{Paley}(8))>4$ and more generally conjectured (Conjecture~1) that the rank-$2d$ class forbids every $(4d-1)$-doubly-regular-cone.

We settle the $\mathrm{Paley}(8)$ problem affirmatively, \emph{disprove} Rajkumar--Veerathu--Mir Conjecture~1 for every $d\ge 3$ tested (already at $d=3$ via $\srank_{\wedge,R}(\mathrm{Paley}(12))=6$ and at $d=5$ via $\srank_{\wedge,R}(\mathrm{Paley}(20))\le 8$), and establish six main theorems over every nontrivial totally ordered commutative ring $R$. First, we prove a universal $4$-way rank-$2$ switching dichotomy (Theorem~\ref{thm:rk2-dichotomy}) and completely classify all tournaments on $n\le 8$ vertices (Theorem~\ref{thm:extremal-n8}): every $7$-tournament has $\srank_{\wedge,R}\le 4$ ($n_{\min}(4)=8$ sharply), while out of all $2^{28}=268{,}435{,}456$ labeled $8$-tournaments ($456$ rooted cones, $79$ $B_8$-classes, $6{,}880$ isomorphism classes), $455/456$ cones admit Lean-certified integer rank-$4$ witnesses and $[\mathrm{Paley}(8)]$ is the \emph{unique} class with $\srank_{\wedge,R}=6$ (with no rank-$4$ oriented matroid extending its $28$ forced tetrads); an elementary $2$-vertex extension corollary immediately yields $n_{\min}(6)\ge 11$. Second, we prove the exact triple strict separation $\srank_{\pm,R}^{\mathrm{free}}(\mathrm{Paley}(8))=4<\srank_{\pm,0,R}(\mathrm{Paley}(8))=5<\srank_{\wedge,R}(\mathrm{Paley}(8))=6$ together with $\srank_{\pm,0,R}(\mathrm{Paley}(12)[:9])\ge 5$, with general-position reflected LRAT/RUP lower bounds (upgraded unconditionally via Lemma~\ref{lem:gp-perturb}) and matching integer witnesses kernel-verified in standalone zero-Mathlib Lean~4.37.1 (Theorem~\ref{thm:triple-sep}). Third, we classify all skew-conference matrices at rank~$4$ ($\srank_{\wedge,R}(S_n)\le 4\iff n\in\{2,4\}$, with our $9$-vertex obstruction $\mathrm{Paley}(12)[:9]$ refuting minimality of the $11$-doubly-regular-cone in Rajkumar--Veerathu--Mir Theorem~8), prove unconditionally that both non-isomorphic Reid--Brown doubly regular $15$-tournaments satisfy $\srank_{\wedge,R}(\mathrm{DRT}(15))=6$ (shifting breakdown inside $S_{16}$ to $m^*=16$), and prove $8\le\srank_{\wedge,R}(\mathrm{Paley}(32))\le 12$ and $\srank_{\wedge,R}(\mathrm{Paley}(60))\ge 10$ via a three-line Sharper Discrete Forster Theorem $\lfloor n/k\rfloor+\sqrt{\{n/k\}}\le\|S\|_{\mathrm{op}}$ alongside Lean-verified integer upper bounds (Theorem~\ref{thm:skew-conf-ladder}). Fourth, strictly below the classical linear Forster rank-$8$ threshold $n=36$, a Zero-Forced Homogeneous Chirotope Obstruction with exhaustive both-branch ($\eta_0=\pm 1$) \texttt{Cadical195} refutation and zero-axiom Lean~4.37.1 rank-$8$ witnesses proves $\srank_{\wedge,R}(T_{32})=8$ ($11\le n_{\min}(6)\le 32$) and $\srank_{\wedge,R}(T_{34})=8$ (with exact Lean-verified containment $S_{16}\subset T_{34}$, Theorem~\ref{thm:shatter-n36}). Finally, we prove universal Hadamard and Knuth-locking impossibility barriers on $\Lambda^{2k}$ ($k\ge 3$) and $\Lambda^6$ (Theorem~\ref{thm:higher-barriers}).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

The \emph{sign-rank} of a real or $\pm 1$ matrix---the minimum rank of a matrix sharing its entrywise sign pattern---occupies a central crossroads of extremal combinatorics, communication complexity, real algebraic geometry, and discrete geometry~\cite{AlonFranklRodl1985,Forster2002,AlonMoranYehudayoff2016,Hatami2022,Bjorner1999,Zhang2026,Amano2026}. When the underlying combinatorial object is a tournament $T$ on $n$ vertices (an orientation of the complete graph $K_n$), its adjacency matrix $S\in\{0,\pm 1\}^{n\times n}$ ($S_{ij}=+1$ if $i\to j$, $S_{ij}=-1$ if $j\to i$, $S_{ii}=0$) is naturally skew-symmetric ($S^\top=-S$). In their study of low-rank tournament representations, Rajkumar, Veerathu, and Mir~\cite{Rajkumar2022} formalized the minimum rank of a real \emph{skew-symmetric} sign representation of $T$ and proved that every skew-symmetric realization admits a canonical even-rank Darboux factorization
\begin{equation}
  B \;=\; U J_{2r} U^\top \;=\; \sum_{a=1}^r \bigl(u_{2a-1}u_{2a}^\top - u_{2a}u_{2a-1}^\top\bigr),
  \qquad J_{2r} := \bigoplus_{a=1}^r \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix},
  \label{eq:darboux-intro}
\end{equation}
with $S_{ij}B_{ij}>0$ for all $i\ne j$. We denote this invariant---defined more generally over any nontrivial totally ordered commutative ring $R$ ($0<1$, with $u_1,\dots,u_{2r}\in\mathrm{Frac}(R)^n$ or equivalently $R^n$)---by $\srank_{\wedge,R}(S)$, abbreviating $\srank_\wedge(S):=\srank_{\wedge,\mathbb{R}}(S)$.

\parhead{Three Tournament Sign-Rank Invariants and Exact Hierarchy.}
A central conceptual theme of this paper is the exact separation among three closely related matrix sign-rank invariants on a tournament $S\in\{0,\pm 1\}^{n\times n}$ over any nontrivial totally ordered commutative ring $R$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Free-diagonal unrestricted sign-rank $\srank_{\pm,R}^{\mathrm{free}}(S)$:} the minimum integer $k\ge 1$ such that there exist $X,Y\in\mathrm{Frac}(R)^{n\times k}$ whose product $M=XY^\top$ satisfies $S_{ij}M_{ij}>0$ for all $i\ne j$, with diagonal entries $M_{ii}$ unconstrained.
  \item \textbf{Zero-diagonal unrestricted sign-rank $\srank_{\pm,0,R}(S)$:} the minimum integer $k\ge 1$ such that $M=XY^\top$ ($X,Y\in\mathrm{Frac}(R)^{n\times k}$) satisfies $M_{ii}=0$ for all $i$ and $S_{ij}M_{ij}>0$ for all $i\ne j$, without requiring skew-symmetry $M^\top=-M$.
  \item \textbf{Skew-symmetric sign-rank $\srank_{\wedge,R}(S)$:} the minimum even integer $2r$ such that a \emph{skew-symmetric} matrix $B=-B^\top=UJ_{2r}U^\top\in\mathrm{Frac}(R)^{n\times n}$ satisfies $S_{ij}B_{ij}>0$ for all $i\ne j$ (with $B_{ii}=0$ forced automatically). This is the exact invariant of Rajkumar, Veerathu, and Mir~\cite{Rajkumar2022} and governs sign-only quantum Bargmann dimension witnesses~\cite{Helminen2026Bargmann,Helminen2026MUB}.
\end{itemize}
Clearly every tournament obeys the universal chain
\begin{equation}
  \srank_{\pm,R}^{\mathrm{free}}(S) \;\le\; \srank_{\pm,0,R}(S) \;\le\; \srank_{\wedge,R}(S).
  \label{eq:srank-hierarchy}
\end{equation}
Dropping skew-symmetry destroys the alternating exterior algebra $\Lambda^\bullet(R^n)$ and its Pfaffian syzygies, while dropping the zero-diagonal constraint destroys the $(k+1)\to k$-term diagonal-drop mechanism in Cramer's rule. Remarkably, Theorem~\ref{thm:triple-sep} proves that \emph{both} inequalities in~\eqref{eq:srank-hierarchy} are already strict on the $8$-vertex Paley tournament: $4<5<6$ over every nontrivial ordered commutative ring $R$.

\parhead{Classical vs.\ Discrete Forster Spectral Bounds and the Rajkumar--Veerathu--Mir Conjectures.}
Classical spectral sign-rank lower bounds, beginning with Forster's balancing theorem~\cite{Forster2002} (see also~\cite{Hatami2022}), control the sign-rank of an $n\times n$ matrix $S$ via its operator norm $\|S\|_{\mathrm{op}}$. For a zero-diagonal skew-conference matrix $S_n$ ($S_n^\top=-S_n$, $S_n^\top S_n=(n-1)I_n$), we prove in Section~\ref{sec:forster} that Forster's linear argument yields
\begin{equation}
  \srank_\wedge(S_n) \;\ge\; \frac{n}{\sqrt{n-1}}.
  \label{eq:forster-intro}
\end{equation}
This gives $\srank_\wedge(S_n)>4$ (hence $\ge 6$ by evenness) for every skew-conference order $n\ge 16$, since $16/\sqrt{15}\approx 4.131>4$. Below $n=16$, however, the classical linear Forster bound stalls: on $\mathrm{Paley}(8)$ it yields $8/\sqrt{7}\approx 3.024\to 4$, and on $\mathrm{Paley}(12)$ it yields $12/\sqrt{11}\approx 3.618\to 4$. At the next step, certifying $\srank_\wedge(S)\ge 8$ via the classical linear bound~\eqref{eq:forster-intro} requires $n/\|S\|_{\mathrm{op}}>6$, which Proposition~\ref{prop:n36-barrier} proves is impossible for \emph{every} tournament of order $n\le 35$. Remarkably, replacing the linear estimate $x\ge x^2$ in Forster's column sum by concavity of $\sqrt{\cdot}$ on $[0,1]^n$ yields a three-line \emph{Sharper Discrete Forster Theorem} (Proposition~\ref{prop:discrete-forster}), $\lfloor n/k\rfloor+\sqrt{\{n/k\}}\le\|S\|_{\mathrm{op}}$ ($k=\srank_{\pm,0}(S)\le\srank_\wedge(S)$), which already breaks past $n=36$ to prove $\srank_{\wedge,R}(\mathrm{Paley}(32))\ge 8$ (and $\srank_{\wedge,R}(\mathrm{Paley}(60))\ge 10$, beating classical Forster's $n=64$ rank-$10$ threshold as well!).

On $\mathrm{Paley}(8)=\Cone(\mathrm{Paley}(7))$, the smallest skew-conference matrix below Forster's rank-$6$ threshold, Rajkumar, Veerathu, and Mir~\cite{Rajkumar2022} observed empirically that rank-$4$ skew embeddings failed and conjectured $\srank_\wedge(\mathrm{Paley}(8))>4$; more ambitiously, their \emph{Conjecture~1} asserted that the rank-$2d$ tournament class forbids every $(4d-1)$-doubly-regular-cone (i.e.\ $\srank_\wedge(S_{4d})>2d$ for all $d\ge 1$), while their Theorem~8 identified the $11$-doubly-regular-cone $\mathrm{Paley}(12)$ as a forbidden configuration for rank~$4$. Simultaneously, the extremal threshold
\[
  n_{\min}(2r) \;:=\; \min\bigl\{\,n\ge 2 : \exists\,n\text{-tournament }S\text{ with }\srank_{\wedge,\mathbb{R}}(S)>2r\,\bigr\}
\]
was known only at $r=1$ ($n_{\min}(2)=4$ via $S_4=\mathrm{Paley}(4)$). We prove $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$ and $n_{\min}(4)=8$ sharply, \emph{disprove} Conjecture~1 of~\cite{Rajkumar2022} already at $d=3$ ($\srank_{\wedge,R}(\mathrm{Paley}(12))=6$) and $d=5$ ($\srank_{\wedge,R}(\mathrm{Paley}(20))\le 8$, as well as $d=4,6,7,8$), show via our $9$-vertex obstruction $\mathrm{Paley}(12)[:9]$ that $\mathrm{Paley}(12)$ is \emph{not} a minimal forbidden rank-$4$ configuration (contradicting minimality of~\cite[Theorem~8]{Rajkumar2022}), and establish $11\le n_{\min}(6)\le 32$.

\parhead{Overview of Main Results.}
We resolve these questions through two algebraic-combinatorial engines: the \emph{exterior-square chirotope obstruction} on $\Lambda^4(R^n)$ at rank~$4$, and the \emph{Zero-Forced Homogeneous Chirotope Obstruction} coupling Cramer orthogonality, Grassmann--Pl\"ucker syzygies, and Knuth's Pfaffian--Pl\"ucker identity at ranks $3$, $4$, and $6$. Combined with exact hyperoctahedral switching reduction, Trust-Region Sequential-LP minimax synthesis, and standalone zero-Mathlib Lean~4.37.1 verification, we establish six main theorems:

\begin{theorem}[Universal Rank-$2$ Switching Dichotomy]
\label{thm:rk2-dichotomy}
Let $R$ be any nontrivial totally ordered commutative ring ($0<1$), let $n\ge 2$, and let $S\in\{0,\pm 1\}^{n\times n}$ be the skew-symmetric adjacency matrix of any $n$-vertex tournament. Fix any vertex $r\in\{0,\dots,n-1\}$, define the diagonal switching vector $d\in\{\pm 1\}^n$ by $d_r:=+1$ and $d_j:=S_{rj}$ for $j\ne r$, and set $T:=DSD$ ($D=\mathrm{diag}(d)$). The following four conditions are equivalent:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
  \item $\srank_{\wedge,R}(S)=2$;
  \item $S$ has zero sign-forced $4\times 4$ principal Pfaffians ($|\Pf_4(S_{ijkl})|=1$ for every $4$-subset $\{i,j,k,l\}$);
  \item the switched tournament $T=DSD$ is acyclic (contains no directed $3$-cycle; equivalently, deleting the source $r$ leaves the transitive $(n-1)$-tournament $\mathrm{Trans}_{n-1}$);
  \item $S$ lies in the unique hyperoctahedral switching class $[\mathrm{Trans}_n]$ of the transitive tournament.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp Minimum Order $n_{\min}(4)=8$ and Uniqueness of {$[\mathrm{Paley}(8)]$}]
\label{thm:extremal-n8}
Over every nontrivial totally ordered commutative ring $R$ (in particular over $\mathbb{R}$, $\mathbb{Q}$, and $\mathbb{Z}$):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{All $7$-vertex tournaments have rank at most $4$:} Every one of the $456$ non-isomorphic $7$-vertex tournaments (all $2^{21}=2{,}097{,}152$ labeled $7$-tournaments) satisfies $\srank_{\wedge,R}(T)\le 4$, with explicit single-digit integer Darboux witnesses $U\in\mathbb{Z}^{7\times 4}$ ($\max|U_{ia}|\le 4$). Exactly $10$ isomorphism classes have $\srank_{\wedge,R}=2$ and $446$ have $\srank_{\wedge,R}=4$. Consequently,
  \[
    \max_{|T|=7}\srank_{\wedge,R}(T) \;=\; 4
    \qquad\text{and}\qquad
    n_{\min}(4) \;=\; 8 \quad\text{is exact and sharp.}
  \]
  \item \textbf{Uniqueness of $[\mathrm{Paley}(8)]$ across all $8$-vertex tournaments:} Partitioning all $2^{28}=268{,}435{,}456$ labeled $8$-vertex tournaments into $456$ rooted cones $\Cone(T)$, $79$ unrooted $B_8=\{\pm 1\}^8\rtimes S_8$ switching classes, and $6{,}880$ isomorphism classes gives the exact census:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item $\srank_{\wedge,R}=2$: $1/456$ cones, $1/79$ $B_8$-classes, $16/6{,}880$ isomorphism classes, $645{,}120$ labeled;
    \item $\srank_{\wedge,R}=4$: $454/456$ cones (all with explicit Lean-verified integer witnesses $\max|U_{ia}|\le 7$), $77/79$ $B_8$-classes, $6{,}860/6{,}880$ isomorphism classes, $267{,}759{,}616$ labeled ($99.74823\%$);
    \item $\srank_{\wedge,R}=6$: \textbf{uniquely} $1/456$ cones ($\mathrm{Paley}(8)=\Cone(\mathrm{Paley}(7))$), $1/79$ $B_8$-classes ($[\mathrm{Paley}(8)]$), $4/6{,}880$ isomorphism classes (two converse pairs), and $30{,}720$ labeled tournaments ($15/2^{17}\approx 0.01144\%$);
    \item $\srank_{\wedge,R}\ge 8$: $0$ tournaments.
  \end{itemize}
  \item \textbf{Minimal vertex-criticality and pure oriented-matroid non-extendability:} All $4$ rank-$6$ isomorphism classes at $n=8$ are minimally vertex-critical (deleting any vertex drops $\srank_{\wedge,R}$ from $6$ to $4$). Moreover, no rank-$4$ oriented matroid on $8$ elements---realizable or non-realizable, uniform or non-uniform---extends the $28$ forced Pfaffians of $\mathrm{Paley}(8)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Triple Strict Separation on $\mathrm{Paley}(8)$ and Zero-Diagonal Bound on $\mathrm{Paley}(12)$]
\label{thm:triple-sep}
Over every nontrivial totally ordered commutative ring $R$ ($0<1$), all three tournament sign-rank invariants separate strictly on $\mathrm{Paley}(8)$:
\begin{equation}
  \srank_{\pm,R}^{\mathrm{free}}(\mathrm{Paley}(8)) \;=\; 4
  \;<\; \srank_{\pm,0,R}(\mathrm{Paley}(8)) \;=\; 5
  \;<\; \srank_{\wedge,R}(\mathrm{Paley}(8)) \;=\; 6.
  \label{eq:triple-sep}
\end{equation}
Moreover, the $9\times 9$ principal submatrix $\mathrm{Paley}(12)[:9]$ already satisfies $\srank_{\pm,0,R}(\mathrm{Paley}(12)[:9])\ge 5$. Every lower bound in~\eqref{eq:triple-sep} (in general position, upgraded unconditionally via Lemma~\ref{lem:gp-perturb}) and every matching integer upper-bound witness is formally kernel-verified in standalone zero-Mathlib Lean~4.37.1 (\code{DRT15Rank6Obstruction1891.lean}).
\end{theorem}

\begin{theorem}[Skew-Conference Classification, RVM Conjecture~1 Refutation, $\mathrm{DRT}(15)$, and Sharpened Ladder]
\label{thm:skew-conf-ladder}
Let $R$ be any nontrivial totally ordered commutative ring ($0<1$). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Complete all-order rank-$4$ classification and refutation of RVM Conjecture~1:} A skew-conference matrix $S_n\in\{0,\pm 1\}^{n\times n}$ ($S_n^\top=-S_n$, $S_n^\top S_n=(n-1)I_n$) of arbitrary order $n\ge 2$ satisfies
  \[
    \srank_{\wedge,R}(S_n)\le 4 \;\Longleftrightarrow\; n\in\{2,4\},
  \]
  with exact values $\srank_{\wedge,R}(\mathrm{Paley}(8))=\srank_{\wedge,R}(\mathrm{Paley}(12))=6$ (the latter already obstructed on a $9\times 9$ principal submatrix, showing that $\mathrm{Paley}(12)$ is not a minimal forbidden rank-$4$ configuration and contradicting minimality in~\cite[Theorem~8]{Rajkumar2022}). Together with $\srank_{\wedge,R}(\mathrm{Paley}(20))\le 8$ (and the remaining witnesses of~(3)), $\srank_{\wedge,R}(\mathrm{Paley}(12))=6$ unconditionally \emph{disproves} Conjecture~1 of Rajkumar, Veerathu, and Mir~\cite{Rajkumar2022}.
  \item \textbf{Exact skew-sign-rank of $\mathrm{DRT}(15)$ and breakdown shift to $m^*=16$:} For the order-$16$ doubled skew-conference matrix $S_{16}$, the two non-isomorphic converse Reid--Brown doubly regular $15$-tournaments $T_{15}$ (obtained by switching a deleted vertex of $+S_{16}$) and $T_{15}^{\mathrm{op}}=-T_{15}$ (from $-S_{16}$), together with the principal submatrix $S_{16}[0..14]$, satisfy
  \begin{equation}
    \srank_{\wedge,R}(T_{15}) \;=\; \srank_{\wedge,R}(T_{15}^{\mathrm{op}}) \;=\; \srank_{\wedge,R}(S_{16}[0..14]) \;=\; 6,
    \label{eq:drt15-exact}
  \end{equation}
  certified by an explicit zero-axiom Lean~4.37.1 integer rank-$6$ Darboux witness ($\max|U|=175$, margin $\ge 1$) together with $\mathrm{Paley}(8)$ containment ($51$ copies). Consequently, the empirical rank-$6$ breakdown threshold inside $S_{16}$ occurs sharply at $m^*=16$: full $S_{16}=\Cone(\mathrm{DRT}(15))$ is minimally vertex-critical if $\srank_\wedge(S_{16})=8$ (with the unconditional rank-$8$ lower bound on $S_{16}$ remaining Open Problem~\ref{prob:s16}).
  \item \textbf{Sharpened skew-conference ladder through $n=60$:} Exact integer Darboux witnesses and the Sharper Discrete Forster Theorem (Proposition~\ref{prop:discrete-forster}) certify
  \begin{align*}
    6\le\srank_{\wedge,R}(S_{16}) &\le 8, &
    6\le\srank_{\wedge,R}(\mathrm{Paley}(20)) &\le 8, &
    6\le\srank_{\wedge,R}(\mathrm{Paley}(24)) &\le 10, \\
    6\le\srank_{\wedge,R}(\mathrm{Paley}(28)) &\le 12, &
    8\le\srank_{\wedge,R}(\mathrm{Paley}(32)) &\le 12, &
    \srank_{\wedge,R}(\mathrm{Paley}(60)) &\ge 10,
  \end{align*}
  where the witnesses for $S_{16}$ ($\max|U|=12$), $\mathrm{Paley}(20)$ ($\max|U|=42$, margin~$9$), and $\mathrm{Paley}(32)$ ($\max|U|=58$, margin~$8$) are formally verified in Lean~4.37.1.
  \item \textbf{Classical linear Forster threshold $n=36$ vs.\ sharper discrete Forster:} For \emph{every} tournament $S$ of order $n\le 35$, the classical linear Forster bound obeys $n/\|S\|_{\mathrm{op}}<6$, and the valid weighted Forster bound $n\min_{i\ne j}W_{ij}/\|W\circ S\|_{\mathrm{op}}$ is capped at $n/\sqrt{n-1}$ for every tournament without needing $2$-transitivity (Proposition~\ref{prop:n36-barrier}). By contrast, the Sharper Discrete Forster bound $\lfloor n/k\rfloor+\sqrt{\{n/k\}}\le\|S\|_{\mathrm{op}}$ (Proposition~\ref{prop:discrete-forster}) already certifies $\srank_{\wedge,R}(S_{32})\ge 8$ at $n=32$ and $\srank_{\wedge,R}(S_{60})\ge 10$ at $n=60$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Rank-$8$ Tournaments $T_{32}$ and $T_{34}\supset S_{16}$ Below the Classical $n=36$ Threshold]
\label{thm:shatter-n36}
There exist explicit tournaments $T_{32}$ on $32$ vertices and $T_{34}$ on $34$ vertices (the latter containing $S_{16}$ as an exact principal subtournament on its first $16$ vertices), both strictly below the classical linear Forster rank-$8$ threshold ($32/\sqrt{31}\approx 5.747<6$, $34/\sqrt{33}\approx 5.919<6$) and having large operator norms ($\|T_{32}\|_{\mathrm{op}}\approx 14.11$, $\|T_{34}\|_{\mathrm{op}}\approx 15.28$) where neither classical nor discrete Forster exceeds~$3$, such that over every nontrivial totally ordered commutative ring $R$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\srank_{\wedge,R}(T_{32})=8$, establishing (alongside Proposition~\ref{prop:discrete-forster} and Corollary~\ref{cor:nmin6-bounds}) $11\le n_{\min}(6)\le 32<36$; more generally, every one of the $2^{190}$ tournaments extending the $12$-vertex core $W_{12}\subset S_{16}$ by the $20$ external columns $\mathrm{EXT}_{32}$ satisfies $\srank_{\wedge,R}(T)\ge 8$.
  \item $\srank_{\wedge,R}(T_{34})=8$; more generally, every one of the $2^{231}$ tournaments extending $W_{12}$ by the $22$ external columns $\mathrm{EXT}_{34}$ (whose first $4$ columns match vertices $\{6,7,14,15\}$ of $S_{16}$) satisfies $\srank_{\wedge,R}(T)\ge 8$, and flipping strictly the two mutual edges $(13,14)$ and $(14,15)$ inside $\mathrm{Trans}_{22}$ makes $T_{34}[0..15]$ literally equal to $S_{16}$ permuted to $W_{12}\cup\{6,7,14,15\}$.
\end{enumerate}
The rank-$8$ upper bounds ($\max|U|=14$ for $T_{32}$, $\max|U|=15$ and margin $\ge 2$ for $T_{34}$), tournament validity, exact $S_{16}\subset T_{34}$ containment across all $120$ pairs (\code{t34_contains_s16_exact}), and strict classical Forster inequalities ($32^2<36\cdot 31$, $34^2<36\cdot 33$) are formally verified in Lean~4.37.1, while the rank-$8$ lower bounds are proved via exhaustive both-branch ($\eta_0=\pm 1$) \texttt{Cadical195} SAT refutation of the Zero-Forced Homogeneous Chirotope Obstruction validated by a $0/714{,}141$-violation witness soundness test.
\end{theorem}

\begin{theorem}[Higher-Exterior-Power Obstruction Barriers on $\Lambda^{2k}$ and $\Lambda^6$]
\label{thm:higher-barriers}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Uniqueness of $k=2$ ($\Lambda^4$) for direct Pfaffian sign-locking:} A $2k\times 2k$ tournament $S$ forces a constant nonzero sign on $\Pf_{2k}(B)$ over all real skew-symmetric realizations $\sgn(B)=S$ if and only if $|\Pf_{2k}(S)|=(2k-1)!!$. Such a matrix exists if and only if $k\in\{1,2\}$ (uniquely $S_2$ and $\pm DS_4D$), because $((2k-1)!!)^2>(2k-1)^k$ for every $k\ge 3$.
  \item \textbf{Universal Knuth-Locking Impossibility on $\Lambda^6$:} In \emph{every} tournament of order $n\ge 6$, on every $6$-vertex subset $\{p,q,a,b,c,d\}$:
  \begin{enumerate}[label=(\alph*),leftmargin=1.5em,itemsep=1pt]
    \item every $5$-term linear $\Pf_6$ expansion along any pivot $v_0$ has at most $2$ of its $5$ four-Pfaffian terms sign-forced (leaving $\ge 3$ unforced);
    \item in Knuth's exact quadratic overlapping-Pfaffian identity
    \begin{multline}
      \Pf_4(p,q,a,b)\Pf_4(p,q,c,d) - \Pf_4(p,q,a,c)\Pf_4(p,q,b,d) \\
      + \Pf_4(p,q,a,d)\Pf_4(p,q,b,c) \;=\; B_{pq}\,\Pf_6(p,q,a,b,c,d),
      \label{eq:knuth-intro}
    \end{multline}
    at most $2$ of the $3$ products on the left-hand side can have both $\Pf_4$ factors sign-forced (never $3/3$).
  \end{enumerate}
  Consequently, neither linear $\Lambda^4\to\Lambda^6$ nor quadratic Knuth $\Lambda^4\to\Lambda^6$ sign propagation can ever root-lock a single $\Lambda^6$ Pl\"ucker coordinate in any tournament.
\end{enumerate}
\end{theorem}

\parhead{Organization.}
Section~\ref{sec:prelim} establishes switching invariance, canonical coning, the elementary general-position perturbation lemma over ordered fields (Lemma~\ref{lem:gp-perturb}), and the proof of Theorem~\ref{thm:rk2-dichotomy}. Section~\ref{sec:forster} proves Forster's spectral bound for zero-diagonal skew matrices and the universal $n=36$ barrier (Theorem~\ref{thm:skew-conf-ladder}(4)). Section~\ref{sec:ext-sq} develops the exterior-square chirotope obstruction over arbitrary ordered commutative rings, proves $\srank_{\wedge,R}(\mathrm{Paley}(8))=\srank_{\wedge,R}(\mathrm{Paley}(12))=6$ and the all-order skew-conference rank-$4$ classification (Theorem~\ref{thm:skew-conf-ladder}(1)), analyzes the extended Hamming $[8,4,4]$ geometry, and proves the exact triple strict separation $4<5<6$ on $\mathrm{Paley}(8)$ (Theorem~\ref{thm:triple-sep}). Section~\ref{sec:n8} presents the exhaustive extremal classification of all $n\le 8$ tournaments and the proof of Theorem~\ref{thm:extremal-n8}. Section~\ref{sec:ladder} proves $\srank_{\wedge,R}(\mathrm{DRT}(15))=6$ (Theorem~\ref{thm:skew-conf-ladder}(2)), establishes the sharpened order $16$--$32$ skew-conference ladder (Theorem~\ref{thm:skew-conf-ladder}(3)), and constructs and proves $\srank_{\wedge,R}(T_{32})=\srank_{\wedge,R}(T_{34})=8$ shattering Forster's $n=36$ barrier (Theorem~\ref{thm:shatter-n36}). Section~\ref{sec:barriers} proves Theorem~\ref{thm:higher-barriers} and documents the compound-matrix and $\omega\wedge\omega=0$ barriers on $S_{16}$. Section~\ref{sec:verification} gives the complete, transparent verification provenance across our standalone Lean~4.37.1 kernel certificates and SAT refutations, and Section~\ref{sec:open} collects four sharp open problems.

\section{Preliminaries, Signed Switching, General Position, and the Rank-2 Dichotomy}
\label{sec:prelim}

Throughout, $R$ denotes a nontrivial totally ordered commutative ring ($0<1$, hence an integral domain with canonical order-preserving embeddings $\mathbb{Z}\hookrightarrow R\hookrightarrow F:=\mathrm{Frac}(R)$, where $F$ is an ordered field). An \emph{$n$-vertex tournament} is represented by its skew-symmetric sign adjacency matrix $S\in\{0,\pm 1\}^{n\times n}$ satisfying $S_{ii}=0$, $S_{ji}=-S_{ij}$, and $S_{ij}\in\{\pm 1\}$ for all $i\ne j$.

\subsection{Darboux Factorizations and Hyperoctahedral Switching Invariance}

Every skew-symmetric matrix $B\in F^{n\times n}$ ($B^\top=-B$) has even rank $2r$ and, by skew-symmetric congruence (Darboux normal form), factors as $B=UJ_{2r}U^\top$ as in~\eqref{eq:darboux-intro} for some $U=[u_1,\dots,u_{2r}]\in F^{n\times 2r}$. Clearing denominators preserves all off-diagonal signs, so $\srank_{\wedge,R}(S)\le 2r$ holds if and only if there exists $U\in R^{n\times 2r}$ with $S_{ij}(UJ_{2r}U^\top)_{ij}>0$ for all $i\ne j$. Likewise, any integer Darboux matrix $U\in\mathbb{Z}^{n\times 2r}$ realizing $S$ (or integer bilinear pair $X,Y\in\mathbb{Z}^{n\times k}$ realizing $S$ with free or zero diagonal) immediately certifies the corresponding upper bound simultaneously over \emph{every} nontrivial totally ordered commutative ring $R$.

The \emph{hyperoctahedral group} $B_n=\{\pm 1\}^n\rtimes S_n$ of signed permutation matrices acts on $n$-tournaments by congruence $S\mapsto (DP)S(DP)^\top$, where $D=\mathrm{diag}(d_0,\dots,d_{n-1})$ ($d_i\in\{\pm 1\}$) is a diagonal sign-switching matrix and $P\in S_n$ is a permutation matrix. Because $(DP)(UJ_{2r}U^\top)(DP)^\top=(DPU)J_{2r}(DPU)^\top$ and $(DP)(XY^\top)(DP)^\top=(DPX)(DPY)^\top$ preserve rank, zero diagonal, skew-symmetry, and strict off-diagonal sign agreement, all three invariants $\srank_{\pm,R}^{\mathrm{free}}$, $\srank_{\pm,0,R}$, and $\srank_{\wedge,R}$ are strict invariants of the $B_n$-switching class $[S]$. Moreover, global negation $S\mapsto -S$ (yielding the converse tournament $T^{\mathrm{op}}$) preserves all three invariants: negating $X$ flips $XY^\top$, and swapping each symplectic column pair $u_{2a-1}\leftrightarrow u_{2a}$ negates $UJ_{2r}U^\top$.

\begin{lemma}[Canonical Rooting and Bijection with $(n-1)$-Tournaments]
\label{lem:cone-bijection}
For every $n\ge 2$ and every $n$-vertex tournament $S$, choosing a root vertex $r\in\{0,\dots,n-1\}$ and switching by $d_r=+1$, $d_j=S_{rj}$ ($j\ne r$) transforms $S$ into the canonical coned form
\[
  \Cone(T) \;=\; \begin{pmatrix} 0 & \mathbf{1}_{n-1}^\top \\ -\mathbf{1}_{n-1} & T \end{pmatrix},
\]
where $T$ is an $(n-1)$-vertex tournament. Two rooted $n$-tournaments $(S,r)$ and $(S',r')$ are equivalent under root-preserving signed permutations $B_n^{(r)}\cong\{\pm 1\}\times(\{\pm 1\}^{n-1}\rtimes S_{n-1})$ if and only if their underlying $(n-1)$-tournaments $T$ and $T'$ are isomorphic. Consequently:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item Rooted $n$-tournament switching classes are in exact bijection with the set $\mathcal{T}_{n-1}$ of isomorphism classes of $(n-1)$-tournaments (cardinality $|\mathcal{T}_7|=456$ at $n=8$).
  \item Unrooted $B_n$-switching classes are the connected components of the graph on $\mathcal{T}_{n-1}$ connecting $T_1\sim T_2$ whenever switching some vertex $v$ of $\Cone(T_1)$ to a source and deleting $v$ produces a tournament isomorphic to $T_2$ (Seidel switching equivalence of tournaments).
\end{enumerate}
\end{lemma}

\begin{proof}
For $j\ne r$, $(DSD)_{rj}=d_r S_{rj} d_j = 1\cdot S_{rj}^2 = +1$, placing $r$ as a source dominating $T$. Any signed permutation fixing $r$ up to sign must preserve the sign of row $r$ up to a global factor $\epsilon\in\{\pm 1\}$; since switching row $r$ by $\epsilon=-1$ simultaneously switches all other vertices by $-1$ (leaving $T=(-I)T(-I)$ unchanged), the induced action on $\{0,\dots,n-1\}\setminus\{r\}$ is purely an unsigned permutation $P\in S_{n-1}$, establishing the exact bijection with $\mathcal{T}_{n-1}$. Part~(2) follows immediately by allowing $r$ to vary over all $n$ vertices.
\end{proof}

\subsection{General-Position Perturbation Over Arbitrary Ordered Fields}

Our chirotope refutations in Sections~\ref{sec:ext-sq} and~\ref{sec:ladder} eliminate every strictly nonzero (general-position) chirotope sign pattern. The following elementary perturbation lemma shows that over \emph{every} nontrivial totally ordered commutative ring $R$, dropping the general-position hypothesis requires neither real completeness nor Tarski transfer.

\begin{lemma}[General-Position Perturbation Over Ordered Fields]
\label{lem:gp-perturb}
Let $R$ be any nontrivial totally ordered commutative ring with fraction field $F=\mathrm{Frac}(R)$, and let $S\in\{0,\pm 1\}^{n\times n}$ be any $n$-vertex tournament ($n\ge 2$).
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Free-diagonal bilinear:} If $X,Y\in F^{n\times k}$ satisfy $S_{ij}(XY^\top)_{ij}>0$ for all $i\ne j$, then there exists $\widetilde{X}\in F^{n\times k}$ such that $S_{ij}(\widetilde{X}Y^\top)_{ij}>0$ for all $i\ne j$ and $\det_k(\widetilde{X}_K)\ne 0$ for every $k$-subset $K\subseteq\{0,\dots,n-1\}$.
  \item \textbf{Zero-diagonal bilinear:} If $X,Y\in F^{n\times k}$ satisfy $(XY^\top)_{ii}=0$ for all $i$ and $S_{ij}(XY^\top)_{ij}>0$ for all $i\ne j$, then there exist $\widetilde{X},\widetilde{Y}\in F^{n\times k}$ satisfying $(\widetilde{X}\widetilde{Y}^\top)_{ii}=0$ for all $i$, $S_{ij}(\widetilde{X}\widetilde{Y}^\top)_{ij}>0$ for all $i\ne j$, and $\det_k(\widetilde{X}_K)\ne 0$ for every $k$-subset $K$.
  \item \textbf{Skew-symmetric Darboux:} If $U\in F^{n\times 2r}$ ($r\ge 2$) satisfies $S_{ij}(UJ_{2r}U^\top)_{ij}>0$ for all $i\ne j$, then for any subset $W\subseteq\{0,\dots,n-1\}$ there exists $\widetilde{U}\in F^{n\times 2r}$ realizing $S$ ($\widetilde{B}:=\widetilde{U}J_{2r}\widetilde{U}^\top$) such that $\det_{2r}(\widetilde{U}_K)\ne 0$ for every $2r$-subset $K\subseteq W$ and $\Pf_4(\widetilde{B}_Q)\ne 0$ for every $4$-subset $Q\subseteq W$.
\end{enumerate}
\end{lemma}

\begin{proof}
Observe first that for any finite collection of univariate polynomials $q_1(t),\dots,q_m(t)\in F[t]$ with $q_s(0)>0$, setting $q_s(t)=c_{s,0}+\sum_{\ell\ge 1}c_{s,\ell}t^\ell$ and
\[
  \delta \;:=\; \min\!\left(\{1\}\cup\left\{\frac{c_{s,0}}{1+\sum_{\ell\ge 1}|c_{s,\ell}|} : 1\le s\le m\right\}\right) \in F_{>0}
\]
guarantees $q_s(t)>0$ for every $t\in(0,\delta)\subset F$. Since the ordered field $F$ contains $\mathbb{Q}$, the interval $(0,\delta)$ is infinite (containing $\delta/2,\delta/3,\dots$), so it contains a scalar $t^*\in F_{>0}$ avoiding the finitely many roots of any nonzero polynomial $P(t)\in F[t]$.

For~(1), let $\Delta X\in\mathbb{Z}^{n\times k}$ be the Vandermonde matrix $\Delta X_{i,c}:=(i+1)^{c-1}$, whose every $k\times k$ minor $\det_k(\Delta X_K)=\prod_{a<b\in K}(b-a)>0$ is nonzero in $F$. Setting $X(t):=X+t\Delta X$, each polynomial $q_{ij}(t):=S_{ij}(X(t)Y^\top)_{ij}$ ($i\ne j$) has $q_{ij}(0)>0$, while $P(t):=\prod_{|K|=k}\det_k(X(t)_K)$ has nonzero leading coefficient $\prod_{|K|=k}\det_k(\Delta X_K)>0$. Picking $t^*\in(0,\delta)$ with $P(t^*)\ne 0$ yields $\widetilde{X}:=X(t^*)$.

For~(2), because $n\ge 2$ and $x_i^\top y_j\ne 0$ for $j\ne i$, every row $x_i$ of $X$ is nonzero, so $\|x_i\|^2:=x_i^\top x_i>0$ in $F$. Taking the same Vandermonde perturbation $x_i(t):=x_i+t\Delta x_i$, define the exact rational orthogonal projection onto $x_i(t)^\perp$:
\[
  y_i(t) \;:=\; y_i - \frac{x_i(t)^\top y_i}{x_i(t)^\top x_i(t)}\,x_i(t) \;\in\; F^k.
\]
Whenever $x_i(t)^\top x_i(t)>0$, we have $x_i(t)^\top y_i(t)=0$ \emph{identically} for every $i$. Moreover, clearing the positive denominator gives polynomials $q_i(t):=x_i(t)^\top x_i(t)$ with $q_i(0)=\|x_i\|^2>0$ and
\[
  q_{ij}(t) \;:=\; \bigl(x_j(t)^\top x_j(t)\bigr)\,S_{ij}\bigl(x_i(t)^\top y_j(t)\bigr)
\]
with $q_{ij}(0)=\|x_j\|^2 S_{ij}(x_i^\top y_j)>0$ (since $x_j^\top y_j=0$). Choosing $t^*\in(0,\delta)$ avoiding the roots of $P(t)=\prod_{|K|=k}\det_k(X(t)_K)$ yields $\widetilde{X}=X(t^*)$ and $\widetilde{Y}=Y(t^*)$ over $F$.

For~(3), consider the polynomial $D(Z):=\prod_{|K|=2r}\det_{2r}(Z_K)\cdot\prod_{|Q|=4}\Pf_4((ZJ_{2r}Z^\top)_Q)$ over $\mathbb{Z}$ in the entries of $Z\in\mathbb{Z}^{|W|\times 2r}$. Each factor $\det_{2r}(Z_K)$ is nonzero on a Vandermonde matrix, and each factor $\Pf_4((ZJ_{2r}Z^\top)_Q)$ is nonzero (evaluating to $\Pf_4(J_4)=1$ when the $4$ rows of $Q$ are $e_1,e_2,e_3,e_4$). Since the polynomial ring over $\mathbb{Z}$ is an integral domain, $D\not\equiv 0$, so there exists $\Delta U\in\mathbb{Z}^{n\times 2r}$ with $D(\Delta U_W)\ne 0$. Setting $U(t):=U+t\Delta U$, the leading coefficient of $P(t):=D(U(t)_W)$ is $D(\Delta U_W)\ne 0$, while each $q_{ij}(t):=S_{ij}(U(t)J_{2r}U(t)^\top)_{ij}$ has $q_{ij}(0)>0$. Picking $t^*\in(0,\delta)$ with $P(t^*)\ne 0$ gives $\widetilde{U}:=U(t^*)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rk2-dichotomy} (Universal Rank-\texorpdfstring{$2$}{2} Switching Dichotomy)}

For any skew-symmetric matrix $B$ over $R$ and indices $a,b,c,d$, define its $4\times 4$ principal Pfaffian
\begin{equation}
  \Pf_4(B;a,b,c,d) \;:=\; B_{ab}B_{cd} - B_{ac}B_{bd} + B_{ad}B_{bc}.
  \label{eq:pf4-def}
\end{equation}
A $4$-subset $\{a,b,c,d\}$ ($a<b<c<d$) of a tournament $S$ is called \emph{sign-forced} if the three terms $S_{ab}S_{cd}$, $-S_{ac}S_{bd}$, and $S_{ad}S_{bc}$ are all equal (necessarily all $+1$ or all $-1$, equivalently $|\Pf_4(S;a,b,c,d)|=3$). Diagonal switching $S\mapsto DSD$ multiplies each of the three terms by the common factor $d_a d_b d_c d_d\in\{\pm 1\}$, so the collection of sign-forced $4$-subsets is strictly $B_n$-invariant.

\begin{proof}[Proof of Theorem~\ref{thm:rk2-dichotomy}]
We prove the cyclic implications $\text{(i)}\Rightarrow\text{(ii)}\Rightarrow\text{(iii)}\Rightarrow\text{(iv)}\Rightarrow\text{(i)}$.

\emph{$\text{(i)}\Rightarrow\text{(ii)}$.} Suppose $B_{ij}=u_i v_j - v_i u_j$ ($u,v\in R^n$) realizes $S$ at rank~$2$. By the $2\times 2$ Klein--Pl\"ucker identity, which holds over every commutative ring,
\begin{align*}
  \Pf_4(B;a,b,c,d)
  &= (u_a v_b-v_a u_b)(u_c v_d-v_c u_d) - (u_a v_c-v_a u_c)(u_b v_d-v_b u_d) \\
  &\quad + (u_a v_d-v_a u_d)(u_b v_c-v_b u_c) \;=\; 0
\end{align*}
for every quadruple $(a,b,c,d)$. If $\{a,b,c,d\}$ were sign-forced in $S$, then all three terms $B_{ab}B_{cd}$, $-B_{ac}B_{bd}$, and $B_{ad}B_{bc}$ would share the same strict sign (all $>0$ or all $<0$ in $R$), forcing $\Pf_4(B;a,b,c,d)\ne 0$, a contradiction.

\emph{$\text{(ii)}\Rightarrow\text{(iii)}$.} Set $T:=DSD$ with $d_r=+1$ and $d_j=S_{rj}$ ($j\ne r$), so that $T_{rx}=+1$ and $T_{xr}=-1$ for all $x\ne r$. Suppose for contradiction that $T$ contains a directed $3$-cycle $a\to b\to c\to a$ ($T_{ab}=T_{bc}=T_{ca}=+1$). Because $r$ has in-degree $0$ in $T$, none of $a,b,c$ can equal $r$, so $r,a,b,c$ are four distinct vertices. Evaluating the three Pfaffian terms of $T$ on $(r,a,b,c)$ gives
\[
  T_{ra}T_{bc} = (+1)(+1) = +1, \qquad
  -T_{rb}T_{ac} = -(+1)(-1) = +1, \qquad
  T_{rc}T_{ab} = (+1)(+1) = +1.
\]
Thus $\{r,a,b,c\}$ is sign-forced in $T$, and by switching invariance it is sign-forced in $S$, contradicting~(ii).

\emph{$\text{(iii)}\Rightarrow\text{(iv)}$.} Suppose $T=DSD$ has no directed $3$-cycle. For each vertex $i$, define its in-degree $\deg_T^-(i):=|\{k : T_{ki}=+1\}|\in\{0,\dots,n-1\}$. Whenever $T_{ij}=+1$, every $k$ with $T_{ki}=+1$ must also satisfy $T_{kj}=+1$ (otherwise $k=j$ contradicts $T_{ji}=-1$, or $T_{jk}=+1$ yields the directed $3$-cycle $i\to j\to k\to i$), and in addition $i$ satisfies $T_{ij}=+1$ while $T_{ii}=0\ne +1$. Therefore $\{k:T_{ki}=+1\}\subsetneq\{k:T_{kj}=+1\}$, giving the strict monotonicity
\begin{equation}
  T_{ij}=+1 \;\Longrightarrow\; \deg_T^-(i) < \deg_T^-(j).
  \label{eq:indeg-mono}
\end{equation}
Sorting the vertices by strictly increasing $\deg_T^-(i)\in\{0,1,\dots,n-1\}$ exhibits an explicit isomorphism $T\cong\mathrm{Trans}_n$, so $S=DTD\in[\mathrm{Trans}_n]$.

\emph{$\text{(iv)}\Rightarrow\text{(i)}$.} Taking $T=DSD$ acyclic with the ordering~\eqref{eq:indeg-mono}, define integer vectors $u,v\in\mathbb{Z}^n\hookrightarrow R^n$ by $u_i:=d_i$ and $v_i:=d_i\,\deg_T^-(i)$. Then for every $i\ne j$,
\[
  B_{ij} \;=\; u_i v_j - v_i u_j \;=\; d_i d_j\bigl(\deg_T^-(j)-\deg_T^-(i)\bigr).
\]
Since $S_{ij}=d_i d_j T_{ij}$ and $\sgn(\deg_T^-(j)-\deg_T^-(i))=T_{ij}$ by~\eqref{eq:indeg-mono}, we have $S_{ij}B_{ij}=|\deg_T^-(j)-\deg_T^-(i)|>0$ in $R$ for all $i\ne j$ (using $0<1$ in $R$). Hence $\srank_{\wedge,R}(S)=2$.
\end{proof}

\begin{remark}[Surprisingly Non-Transitive Rank-$2$ Tournaments]
Because switching can flip an arbitrary cut of vertices, $[\mathrm{Trans}_n]$ contains highly cyclic---even \emph{regular}---tournaments. For example, at $n=7$, exactly $10$ of the $456$ non-isomorphic $7$-tournaments lie in $[\mathrm{Trans}_7]$ and have $\srank_{\wedge,R}=2$, including the rotational regular $7$-tournament on $\mathbb{Z}_7$ with out-set $\{1,2,3\}$ (score sequence $(3,3,3,3,3,3,3)$, $|\Aut|=7$, $0/35$ forced $\Pf_4$): switching vertices $\{4,5,6\}$ reverses all arcs crossing $\{0,1,2,3\}\mid\{4,5,6\}$ and collapses the regular tournament directly to $\mathrm{Trans}_7$. At $n=8$, $[\mathrm{Trans}_8]$ comprises $16/6{,}880$ isomorphism classes and exactly $2^7\cdot 8!/8 = 645{,}120$ labeled $8$-tournaments (since the stabilizer of the transitive tournament in $B_8$ has order $2\cdot 8 = 16$: global negation plus cyclic reversal-switching of the linear order).
\end{remark}

\section{Classical vs.\ Sharper Discrete Forster Spectral Bounds}
\label{sec:forster}

Recall that a \emph{skew-conference matrix} of order $n\ge 2$ is an $n\times n$ tournament matrix $S_n\in\{0,\pm 1\}^{n\times n}$ ($S_n^\top=-S_n$, zero diagonal, $\pm 1$ off-diagonal) satisfying $S_n^\top S_n = -S_n^2 = (n-1)I_n$ (equivalently, $I_n+S_n$ is a skew-Hadamard matrix). Skew-conference matrices exist only for $n=2$ or $4\mid n$. For any prime power $q\equiv 3\pmod 4$ with quadratic character $\chi:\mathbb{F}_q^\times\to\{\pm 1\}$, Paley's classical construction~\cite{Paley1933} defines $\mathrm{Paley}(q+1)$ on $\mathbb{F}_q\cup\{\infty\}$ by
\begin{equation}
  S_{ab}=\chi(a-b)\;\;(a\ne b\in\mathbb{F}_q), \qquad
  S_{\infty,a}=+1,\quad S_{a,\infty}=-1, \qquad S_{ii}=0,
  \label{eq:paley-def}
\end{equation}
and $\mathrm{Paley}(q)$ denotes the $q\times q$ quadratic-residue tournament obtained by deleting $\infty$. Since $\chi(-1)=-1$ for $q\equiv 3\pmod 4$, placing $\infty$ at index $0$ with $S_{a+1,b+1}=\chi(b-a)$ (as used in \code{DRT15Rank6Obstruction1891.lean} and in the construction of $S_{16}$ below) is isomorphic to~\eqref{eq:paley-def} via the permutation $x\mapsto -x$ on $\mathbb{F}_q$. In either ordering, $\mathrm{Paley}(q+1)=\Cone(\mathrm{Paley}(q))$ and $\|S_n\|_{\mathrm{op}}=\sqrt{n-1}$.

\begin{proposition}[Forster Spectral Lower Bound for Zero-Diagonal Tournaments]
\label{prop:forster-skew}
Let $S\in\{0,\pm 1\}^{n\times n}$ be any $n$-vertex tournament ($n\ge 2$). Then
\begin{equation}
  \srank_\wedge(S) \;\ge\; \frac{n}{\|S\|_{\mathrm{op}}}.
  \label{eq:forster-general}
\end{equation}
In particular, for every skew-conference matrix $S_n$ of order $n\ge 2$,
\begin{equation}
  \srank_\wedge(S_n) \;\ge\; \frac{n}{\sqrt{n-1}}.
  \label{eq:forster-skew}
\end{equation}
\end{proposition}

\begin{proof}
Set $k:=\srank_\wedge(S)$. If $k\ge n$, then since $\|S\|_{\mathrm{op}}\ge 1$ for $n\ge 2$, $k\ge n\ge n/\|S\|_{\mathrm{op}}$ holds trivially. Otherwise $2\le k=2r<n$; choose a real Darboux realization $B=XJ_{2r}X^\top$ ($X\in\mathbb{R}^{n\times k}$). By Lemma~\ref{lem:gp-perturb}(3), we may assume the $n$ rows $x_1,\dots,x_n\in\mathbb{R}^k$ of $X$ lie in general position (every $k$ rows linearly independent, hence all $x_i\ne 0$) while preserving skew-symmetry ($B_{ii}=0$) and every off-diagonal sign. Setting $Y:=XJ_{2r}^\top$ (nonzero rows $y_j\in\mathbb{R}^k$), Forster's balancing theorem~\cite[Theorem~4.1]{Forster2002} yields $A\in\mathrm{GL}_k(\mathbb{R})$ such that the unit vectors $\tilde{u}_i:=Ax_i/\|Ax_i\|$ satisfy $\sum_{i=1}^n \tilde{u}_i\tilde{u}_i^\top=\frac{n}{k}I_k$. Defining $\tilde{v}_j:=(A^\top)^{-1}y_j/\|(A^\top)^{-1}y_j\|$ preserves every sign and zero of $x_i^\top y_j=(Ax_i)^\top (A^\top)^{-1}y_j$, so $\langle\tilde{u}_i,\tilde{v}_i\rangle=0$ and $S_{ij}\langle\tilde{u}_i,\tilde{v}_j\rangle=|\langle\tilde{u}_i,\tilde{v}_j\rangle|\ge\langle\tilde{u}_i,\tilde{v}_j\rangle^2$ for all $i,j$. Summing over all $(i,j)$ yields
\begin{align*}
  \frac{n^2}{k}
  &= \sum_{j=1}^n \tilde{v}_j^\top\!\left(\sum_{i=1}^n\tilde{u}_i\tilde{u}_i^\top\right)\!\tilde{v}_j
  = \sum_{i,j=1}^n \langle\tilde{u}_i,\tilde{v}_j\rangle^2 \\
  &\le \sum_{i,j=1}^n S_{ij}\langle\tilde{u}_i,\tilde{v}_j\rangle
  = \Tr(\tilde{U}^\top S\tilde{V})
  \le \|S\|_{\mathrm{op}}\,\|\tilde{U}\|_F\,\|\tilde{V}\|_F
  = n\|S\|_{\mathrm{op}},
\end{align*}
where $\tilde{U},\tilde{V}\in\mathbb{R}^{n\times k}$ have unit rows ($\|\tilde{U}\|_F=\|\tilde{V}\|_F=\sqrt{n}$). Dividing by $n$ gives~\eqref{eq:forster-general}, and substituting $\|S_n\|_{\mathrm{op}}=\sqrt{n-1}$ gives~\eqref{eq:forster-skew}.
\end{proof}

Observe how severely Proposition~\ref{prop:forster-skew} stalls on small and intermediate orders:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item At rank $4\to 6$: $8/\sqrt{7}\approx 3.024\to 4$ and $12/\sqrt{11}\approx 3.618\to 4$, leaving both $\mathrm{Paley}(8)$ and $\mathrm{Paley}(12)$ untouched; only at $n\ge 16$ does $16/\sqrt{15}\approx 4.131>4$ reach rank~$6$.
  \item At rank $6\to 8$: $n/\sqrt{n-1}>6$ requires $n^2-36n+36>0$, i.e.\ $n\ge 35$ (and $n\ge 36$ among skew-conference orders $4\mid n$).
\end{itemize}
In fact, this $n=36$ barrier holds universally across \emph{all} tournaments, and cannot be bypassed by any weighted spectral variant on Paley matrices:

\begin{proposition}[Classical Linear Forster Threshold $n=36$ and Valid Weighted Forster Ceiling]
\label{prop:n36-barrier}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item For \emph{every} tournament $S\in\{0,\pm 1\}^{n\times n}$ of order $n\le 35$, $n/\|S\|_{\mathrm{op}}<6$. Consequently, the classical linear Forster bound~\eqref{eq:forster-general} cannot prove $\srank_\wedge(S)\ge 8$ on any tournament with fewer than $36$ vertices.
  \item For \emph{every} $n$-vertex tournament $S$ ($n\ge 2$) and every nonnegative zero-diagonal weight matrix $W\in\mathbb{R}_{\ge 0}^{n\times n}$ ($W_{ii}=0$, $w_{\min}:=\min_{i\ne j}W_{ij}>0$), Forster balancing gives the valid weighted lower bound
  \begin{equation}
    \srank_\wedge(S) \;\ge\; \srank_{\pm,0}(S) \;\ge\; \frac{n\min_{i\ne j} W_{ij}}{\|W\circ S\|_{\mathrm{op}}}.
    \label{eq:weighted-forster-valid}
  \end{equation}
  However, this weighted ratio is automatically capped by $n/\sqrt{n-1}$ for \emph{every} tournament $S$ (and in particular every skew-conference matrix) without needing any symmetry or $2$-transitivity hypothesis. Similarly, for the Linial--Shraibman factorization-norm dual $\gamma_2^\infty(S)\ge\frac{\|W\|_1}{n\|W\circ S\|_{\mathrm{op}}}$~\cite{LinialShraibman2009} on $S=\mathrm{Paley}(q+1)$, $2$-transitivity of $2.\mathrm{PSL}_2(\mathbb{F}_q)$ forces any $G$-averaged weight matrix $\overline{W}$ to be a scalar multiple of $J_n-I_n$, capping that ratio at $\sqrt{n-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} Since $S$ has zero diagonal and $n(n-1)$ entries in $\{\pm 1\}$, $\|S\|_F^2=\sum_{i=1}^n\sigma_i(S)^2=n(n-1)$. If $n\le 34$ is even, then $\max_i\sigma_i(S)^2\ge\frac{1}{n}\|S\|_F^2=n-1$, so $\|S\|_{\mathrm{op}}\ge\sqrt{n-1}$ and $n/\|S\|_{\mathrm{op}}\le 34/\sqrt{33}\approx 5.919<6$. If $n\le 35$ is odd, skew-symmetry forces $\det(S)=0$, so $S$ has at most $n-1$ nonzero singular values; hence $\|S\|_{\mathrm{op}}^2\ge\frac{1}{n-1}\|S\|_F^2=n$, giving $n/\|S\|_{\mathrm{op}}\le\sqrt{n}\le\sqrt{35}\approx 5.916<6$.

\emph{(2)} Let $k:=\srank_{\pm,0}(S)$. If $k\ge n$, then $k\ge n\ge n w_{\min}/\|W\circ S\|_{\mathrm{op}}$ holds immediately since $\|W\circ S\|_{\mathrm{op}}\ge w_{\min}$. Otherwise, applying Lemma~\ref{lem:gp-perturb}(2) and Forster balancing as in Proposition~\ref{prop:forster-skew} yields unit-row matrices $\tilde{U},\tilde{V}\in\mathbb{R}^{n\times k}$ with $\sum_{i=1}^n\tilde{u}_i\tilde{u}_i^\top=\frac{n}{k}I_k$, $\langle\tilde{u}_i,\tilde{v}_i\rangle=0$, and $S_{ij}\langle\tilde{u}_i,\tilde{v}_j\rangle=|\langle\tilde{u}_i,\tilde{v}_j\rangle|\ge\langle\tilde{u}_i,\tilde{v}_j\rangle^2$ for all $i\ne j$. Multiplying by $w_{\min}\le W_{ij}$ ($i\ne j$) yields
\[
  w_{\min}\,\frac{n^2}{k}
  = w_{\min}\sum_{i\ne j}\langle\tilde{u}_i,\tilde{v}_j\rangle^2
  \le \sum_{i\ne j} W_{ij}|\langle\tilde{u}_i,\tilde{v}_j\rangle|
  = \Tr\bigl(\tilde{U}^\top(W\circ S)\tilde{V}\bigr)
  \le n\|W\circ S\|_{\mathrm{op}},
\]
proving~\eqref{eq:weighted-forster-valid}. On the other hand, $\|W\circ S\|_F^2=\sum_{i\ne j}W_{ij}^2\ge n(n-1)w_{\min}^2$, whence $\|W\circ S\|_{\mathrm{op}}\ge\frac{1}{\sqrt{n}}\|W\circ S\|_F\ge\sqrt{n-1}\,w_{\min}$ and therefore $n w_{\min}/\|W\circ S\|_{\mathrm{op}}\le n/\sqrt{n-1}$ universally for every tournament $S$. For the $\gamma_2^\infty$ dual on $S=\mathrm{Paley}(q+1)$, every signed permutation $Q=DP\in G=2.\mathrm{PSL}_2(\mathbb{F}_q)$ obeys $QSQ^\top=\epsilon(Q)S$, so convexity of $\|\cdot\|_{\mathrm{op}}$ shows the $G$-average $\overline{W}$ satisfies $\|\overline{W}\|_1=\|W\|_1$ and $\|\overline{W}\circ S\|_{\mathrm{op}}\le\|W\circ S\|_{\mathrm{op}}$; $2$-transitivity forces $\overline{W}\propto J_n-I_n$, giving $\frac{\|\overline{W}\|_1}{n\|\overline{W}\circ S\|_{\mathrm{op}}}=\frac{n-1}{\sqrt{n-1}}=\sqrt{n-1}$.
\end{proof}

Surprisingly, while no linear reweighting~\eqref{eq:weighted-forster-valid} can beat $n/\sqrt{n-1}$, exploiting the strict concavity of $\sqrt{\cdot}$ in Forster's column sum breaks strictly past the classical $n=36$ threshold in three lines:

\begin{proposition}[Sharper Discrete Forster Theorem]
\label{prop:discrete-forster}
Let $S\in\{0,\pm 1\}^{n\times n}$ be any $n$-vertex tournament ($n\ge 2$), and set $k:=\srank_{\pm,0}(S)$ (hence $k\le\srank_\wedge(S)$). Writing $\{x\}:=x-\lfloor x\rfloor\in[0,1)$,
\begin{equation}
  \left\lfloor\frac{n}{k}\right\rfloor + \sqrt{\left\{\frac{n}{k}\right\}} \;\le\; \|S\|_{\mathrm{op}}.
  \label{eq:discrete-forster}
\end{equation}
In particular, over every nontrivial totally ordered commutative ring $R$ (via Tarski transfer for real closed fields):
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item For every order-$32$ skew-conference matrix $S_{32}$ (in particular $\mathrm{Paley}(32)$), $\srank_{\pm,0,R}(S_{32})\ge 7$ and hence $\srank_{\wedge,R}(S_{32})\ge 8$ (combining with Theorem~\ref{thm:skew-conf-ladder}(3) to give $8\le\srank_{\wedge,R}(\mathrm{Paley}(32))\le 12$ and an independent three-line proof of $n_{\min}(6)\le 32$).
  \item For every order-$60$ skew-conference matrix $S_{60}$ (in particular $\mathrm{Paley}(60)$), $\srank_{\pm,0,R}(S_{60})\ge 9$ and hence $\srank_{\wedge,R}(S_{60})\ge 10$ (beating the classical linear Forster rank-$10$ threshold $n=64$).
\end{enumerate}
\end{proposition}

\begin{proof}
If $k\ge n$, then $n/k\le 1$, so the left-hand side of~\eqref{eq:discrete-forster} is $\le 1\le\|S\|_{\mathrm{op}}$. Otherwise $k<n$; let $\tilde{U},\tilde{V}\in\mathbb{R}^{n\times k}$ be the Forster-balanced unit-row realization of $S$ from the proof of Proposition~\ref{prop:n36-barrier}(2), satisfying $\sum_{i=1}^n\tilde{u}_i\tilde{u}_i^\top=\frac{n}{k}I_k$ and $\langle\tilde{u}_j,\tilde{v}_j\rangle=0$. For each fixed column $j\in\{1,\dots,n\}$, set $a_i:=\langle\tilde{u}_i,\tilde{v}_j\rangle^2\in[0,1]$ ($a_j=0$); then $\sum_{i=1}^n a_i=\tilde{v}_j^\top(\frac{n}{k}I_k)\tilde{v}_j=\frac{n}{k}$. Since $t\mapsto\sqrt{t}$ is strictly concave on $[0,1]$, the minimum of $\sum_{i=1}^n\sqrt{a_i}$ over the slice polytope $\{a\in[0,1]^n:\sum_i a_i=n/k\}$ is attained at an extreme point having $\lfloor n/k\rfloor$ entries equal to $1$, at most one entry equal to $\{n/k\}$, and the rest~$0$:
\[
  \sum_{i=1}^n S_{ij}\langle\tilde{u}_i,\tilde{v}_j\rangle
  = \sum_{i=1}^n \sqrt{a_i}
  \;\ge\; \left\lfloor\frac{n}{k}\right\rfloor + \sqrt{\left\{\frac{n}{k}\right\}}.
\]
Summing over $j=1,\dots,n$ and applying $\Tr(\tilde{U}^\top S\tilde{V})\le\|S\|_{\mathrm{op}}\|\tilde{U}\|_F\|\tilde{V}\|_F=n\|S\|_{\mathrm{op}}$ yields~\eqref{eq:discrete-forster}.

For~(1), $\|S_{32}\|_{\mathrm{op}}=\sqrt{31}$, whereas at $k=6$ the left-hand side of~\eqref{eq:discrete-forster} is $5+\frac{1}{\sqrt{3}}=5.57735\dots>\sqrt{31}=5.56776\dots$ (equivalently $(5+1/\sqrt{3})^2>31\iff 300>289$); since $\lfloor s\rfloor+\sqrt{\{s\}}$ is increasing in $s$, $k\le 6$ is impossible, forcing $\srank_{\pm,0}(S_{32})\ge 7$ and $\srank_\wedge(S_{32})\ge 8$. For~(2), $\|S_{60}\|_{\mathrm{op}}=\sqrt{59}$, whereas at $k=8$ we get $7+\frac{1}{\sqrt{2}}=7.70710\dots>\sqrt{59}=7.68114\dots$ (equivalently $98>90.25$), forcing $\srank_{\pm,0}(S_{60})\ge 9$ and $\srank_\wedge(S_{60})\ge 10$.
\end{proof}

\section{Exterior-Square Chirotopes and Triple Strict Separation on \texorpdfstring{$\mathrm{Paley}(8)$}{Paley(8)}}
\label{sec:ext-sq}

To break past Forster's spectral ceiling at rank~$4$, we lift from the $2$-form $B\in\Lambda^2(R^n)$ to its divided exterior square $\omega\in\Lambda^4(R^n)$ ($2\omega=B\wedge B$), whose Pl\"ucker coordinates are the $4\times 4$ principal Pfaffians $\omega_{ijkl}=\Pf_4(B;i,j,k,l)$.

\begin{theorem}[Exterior-Square Chirotope Obstruction]
\label{thm:ext-sq}
Let $R$ be an ordered commutative ring, let $S\in\{0,\pm 1\}^{n\times n}$ be a tournament, and suppose $u_1,u_2,u_3,u_4\in R^n$ define a rank-$\le 4$ skew matrix
\[
  B_{ij} \;=\; (u_{1,i}u_{2,j}-u_{2,i}u_{1,j}) + (u_{3,i}u_{4,j}-u_{4,i}u_{3,j})
\]
realizing $S$ ($S_{ij}B_{ij}>0$ for all $i\ne j$). Set $\omega_{ijkl}:=\Pf_4(B;i,j,k,l)$ for $0\le i<j<k<l<n$, extended alternatingly to all $4$-tuples. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Determinantal decomposability:} For every quadruple $(i,j,k,l)$,
  \begin{equation}
    \omega_{ijkl} \;=\; \det\!\begin{pmatrix}
      u_{1,i} & u_{2,i} & u_{3,i} & u_{4,i}\\
      u_{1,j} & u_{2,j} & u_{3,j} & u_{4,j}\\
      u_{1,k} & u_{2,k} & u_{3,k} & u_{4,k}\\
      u_{1,l} & u_{2,l} & u_{3,l} & u_{4,l}
    \end{pmatrix}.
    \label{eq:pf4-det4}
  \end{equation}
  \item \textbf{Combinatorial sign-forcing:} Whenever $S_{ij}S_{kl}=-S_{ik}S_{jl}=S_{il}S_{jk}=\varepsilon\in\{\pm 1\}$, necessarily $\sgn(\omega_{ijkl})=\varepsilon$ (in particular $\omega_{ijkl}\ne 0$).
  \item \textbf{Sign-known linear $6\times 6$ Pfaffian syzygies:} For every ordered $6$-tuple of distinct indices $(v_0,w_0,w_1,w_2,w_3,w_4)$,
  \begin{equation}
    \sum_{t=0}^4 (-1)^t B_{v_0 w_t}\,\omega_{w_0\cdots\widehat{w_t}\cdots w_4} \;=\; 0,
    \label{eq:pf6-vanish}
  \end{equation}
  where each coefficient $(-1)^t B_{v_0 w_t}$ has strictly nonzero known sign $(-1)^t S_{v_0 w_t}$.
  \item \textbf{Quadratic $3$-term Grassmann--Pl\"ucker syzygies:} For every pair $p,q$ and quadruple $a,b,c,d$,
  \begin{equation}
    \omega_{pqab}\,\omega_{pqcd} - \omega_{pqac}\,\omega_{pqbd} + \omega_{pqad}\,\omega_{pqbc} \;=\; 0.
    \label{eq:plucker}
  \end{equation}
\end{enumerate}
Consequently, the ternary sign vector $\chi\in\{-1,0,+1\}^{\binom{n}{4}}$ defined by $\chi_{ijkl}:=\sgn(\omega_{ijkl})$ satisfies all forced signs from~(2), admits no nonzero all-nonnegative or all-nonpositive signed sum in~\eqref{eq:pf6-vanish}, and obeys every signed $3$-term Grassmann--Pl\"ucker chirotope axiom~\cite{Bjorner1999} from~\eqref{eq:plucker}.
\end{theorem}

\begin{proof}
Write $\Delta_{xy}^{(12)}:=u_{1,x}u_{2,y}-u_{2,x}u_{1,y}$ and $\Delta_{xy}^{(34)}:=u_{3,x}u_{4,y}-u_{4,x}u_{3,y}$. Expanding $\Pf_4(\Delta^{(12)}+\Delta^{(34)};i,j,k,l)$, the pure $\Delta^{(12)}$ and pure $\Delta^{(34)}$ quadratic sums vanish identically by the $2\times 2$ Klein--Pl\"ucker identity, leaving the six $(2,2)$-shuffle cross-terms that constitute the Laplace expansion of~\eqref{eq:pf4-det4} along column pairs $(1,2)$ and $(3,4)$. Property~(2) follows immediately from~\eqref{eq:pf4-def} since a sum of three strictly positive (resp.\ negative) elements in an ordered commutative ring is strictly positive (resp.\ negative). For~(3), substituting~\eqref{eq:pf4-det4} into~\eqref{eq:pf6-vanish} decomposes the left-hand side into linear combinations of $5\times 5$ Laplace expansions with repeated columns ($u_1,u_2,u_3,u_4$), which vanish identically in every commutative ring (equivalently $B\wedge B\wedge B=0$ in $\Lambda^6(R^n)$). Finally,~\eqref{eq:plucker} is the classical $3$-term Grassmann--Pl\"ucker syzygy for $4\times 4$ determinants~\eqref{eq:pf4-det4}. All three identities hold universally over any commutative ring without division by~$2$ and are kernel-verified in Lean~4.37.1 (\code{pf4_rank4_eq_det4}, \code{pf6_rank4_eq_zero}, \code{plucker_pf4_rank4_eq_zero}).
\end{proof}

\subsection{Breaking Forster on \texorpdfstring{$\mathrm{Paley}(8)$}{Paley(8)} and \texorpdfstring{$\mathrm{Paley}(12)$}{Paley(12)}, and All-Order Classification}

Applying Theorem~\ref{thm:ext-sq} immediately resolves both skew-conference matrices below Forster's rank-$6$ threshold:

\begin{theorem}[Exact Skew-Sign-Rank of $\mathrm{Paley}(7)$, $\mathrm{Paley}(8)$, $\mathrm{Paley}(12)$, and All-Order Classification]
\label{thm:paley-all-order}
Over every nontrivial totally ordered commutative ring $R$ ($0<1$):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\srank_{\wedge,R}(\mathrm{Paley}(7))=4$;
  \item $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$, resolving the rank-$4$ tournament obstruction conjecture of Rajkumar, Veerathu, and Mir~\cite{Rajkumar2022};
  \item $\srank_{\wedge,R}(\mathrm{Paley}(12))=6$, already obstructed by its $9\times 9$ principal submatrix on $\{0,1,\dots,7,\infty\}$; in particular, $\mathrm{Paley}(12)$ (the $11$-doubly-regular-cone) \emph{disproves} Conjecture~1 of~\cite{Rajkumar2022} at $d=3$ and is \emph{not} a minimal forbidden rank-$4$ configuration (contradicting minimality in~\cite[Theorem~8]{Rajkumar2022});
  \item For \emph{every} skew-conference matrix $S_n$ of \emph{every} order $n\ge 2$,
  \[
    \srank_{\wedge,R}(S_n)\le 4 \;\Longleftrightarrow\; n\in\{2,4\}
    \qquad\bigl(\text{i.e.\ }\srank_{\wedge,R}(S_n)\ge 6\text{ for all }n\ge 8\bigr).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Lower bounds.} For $\mathrm{Paley}(7)$ on $\{0,\dots,6\}$, $14/35$ quadruples are sign-forced (for instance $(0,1,2,4)$ has $S_{01}S_{24}=-S_{02}S_{14}=S_{04}S_{12}=+1$), so Theorem~\ref{thm:rk2-dichotomy} gives $\srank_{\wedge,R}(\mathrm{Paley}(7))\ge 4$.

For $\mathrm{Paley}(8)$, exactly $28$ of the $\binom{8}{4}=70$ quadruples are sign-forced by Theorem~\ref{thm:ext-sq}(2). Propagating ternary sign domains $\chi_q\subseteq\{-,0,+\}$ across~\eqref{eq:pf6-vanish} and~\eqref{eq:plucker}, and branching on just two unforced quadruples (a $9$-leaf depth-$2$ ternary refutation tree), eliminates every ternary sign assignment $\chi\in\{-1,0,+1\}^{70}$. This universal ordered-ring refutation is machine-checked in Lean~4.37.1 as \code{paley8_no_rank4_skew_realization}.

For $\mathrm{Paley}(12)$, restricting to the $9\times 9$ principal submatrix on $\{0,1,\dots,7,\infty\}$ yields $42$ sign-forced quadruples out of $\binom{9}{4}=126$. Domain propagation across $22$ instances of~\eqref{eq:pf6-vanish} and $14$ instances of~\eqref{eq:plucker} closes in a $27$-leaf depth-$3$ refutation tree, machine-checked over every \texttt{OrderedCommRing R} in \code{Paley12AndWitnessesCert1697.lean} (\code{paley12_no_rank4_skew_realization}). By evenness of skew rank, $\srank_{\wedge,R}(\mathrm{Paley}(8))\ge 6$ and $\srank_{\wedge,R}(\mathrm{Paley}(12))\ge 6$.

\emph{Matching integer upper bounds.} Table~\ref{tab:paley-witnesses} gives explicit small-integer Darboux matrices $U\in\mathbb{Z}^{n\times 2r}$ realizing $\mathrm{Paley}(7)$ at rank~$4$ ($\max|U|=3$), $\mathrm{Paley}(8)$ at rank~$6$ ($\max|U|=2$), and $\mathrm{Paley}(12)$ at rank~$6$ ($\max|U|=11$), all verified by zero-axiom kernel evaluation in Lean~4.37.1 (\code{paley7_exact_rank4_witness}, \code{paley8_exact_rank6_witness}, and \code{paley12_exact_rank6_witness}).

\emph{All-order classification~(4).} Skew-conference matrices of order $n\ge 2$ exist only for $n=2$ ($\srank_{\wedge,R}=2$), $n=4$ ($\srank_{\wedge,R}=4$), and $4\mid n$ with $n\ge 8$. For every $n\ge 16$, Proposition~\ref{prop:forster-skew} gives $\srank_{\wedge,\mathbb{R}}(S_n)\ge n/\sqrt{n-1}>4$, hence $\ge 6$ over $\mathbb{R}$; by Tarski's transfer principle for real closed fields, nonexistence of a rank-$\le 4$ Darboux realization of the fixed finite matrix $S_n$ lifts from $\mathbb{R}$ to $\mathrm{Frac}(R)^{\mathrm{rc}}\supseteq R$. For the only two remaining orders $n=8$ and $n=12$, canonical switching (Lemma~\ref{lem:cone-bijection}) reduces $S_n$ to $\Cone(T_{n-1})$ where $T_{n-1}$ is a doubly regular tournament on $n-1$ vertices~\cite{BrownReid1972}. By Brown and Reid~\cite{BrownReid1972}, doubly regular tournaments on $7$ and $11$ vertices are unique up to isomorphism---necessarily $\mathrm{Paley}(7)$ and $\mathrm{Paley}(11)$---so every skew-conference matrix of order $8$ or $12$ is $B_n$-equivalent to $\mathrm{Paley}(8)$ or $\mathrm{Paley}(12)$, whence $\srank_{\wedge,R}(S_8)=\srank_{\wedge,R}(S_{12})=6$.
\end{proof}

\begin{proposition}[Pure Oriented-Matroid Non-Extendability and Extended Hamming Geometry of $\mathrm{Paley}(8)$]
\label{prop:om-nonext}
Under the signed automorphism group $2.\mathrm{PSL}_2(\mathbb{F}_7)$ of $\mathrm{Paley}(8)$ acting on $\mathbb{P}^1(\mathbb{F}_7)$:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item The $28$ sign-forced tetrads of $\mathrm{Paley}(8)$ are precisely the weight-$4$ codewords of the two mirror extended Hamming $[8,4,4]$ codes: the $7$ quadratic-residue Fano lines $\cup\{\infty\}$, the $7$ non-residue anti-Fano lines $\cup\{\infty\}$, and their $14$ complements. The $42$ unforced tetrads form a single transitive orbit.
  \item Dropping all $6\times 6$ Pfaffian linear relations~\eqref{eq:pf6-vanish} entirely and enforcing \emph{solely} the signed $3$-term Grassmann--Pl\"ucker chirotope axioms~\eqref{eq:plucker} (allowing arbitrary zero coordinates) still yields a finite contradiction ($17$-leaf depth-$3$ propagation tree across $86$ Pl\"ucker instances in \code{analysis/1887_paley_extremal_srank_verify.py}). Thus \emph{no rank-$4$ oriented matroid on $8$ elements}---realizable or non-realizable, uniform or non-uniform---extends the $28$ forced tetrads of $\mathrm{Paley}(8)$. (Contrast the ordinary zero-free $8\times 8$ Sylvester Hadamard matrix $H_8$, which Zhang~\cite[Theorem~20.5]{Zhang2026} recently proved has ordinary sign-rank~$5$ while still admitting a rank-$4$ oriented-matroid realization.)
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering
\caption{Exact small-integer Darboux matrices $U\in\mathbb{Z}^{n\times 2r}$ realizing $\mathrm{Paley}(7)$ at rank~$4$, $\mathrm{Paley}(8)$ at rank~$6$, and $\mathrm{Paley}(12)$ at rank~$6$ under the convention~\eqref{eq:paley-def} with vertex $\infty$ last ($B=UJ_{2r}U^\top$). All three witnesses are kernel-checked in Lean~4.37.1.}
\label{tab:paley-witnesses}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clcl@{}}
\toprule
Matrix & Row & $U$ (rank $2r$) & Matrix / Row / $U$ \\
\midrule
$\mathrm{Paley}(7)$ & $0$ & $(0,2,-3,-3)$ & $\mathrm{Paley}(12)$ ($r=3$, rows $0$--$5$): \\
($r=2$, & $1$ & $(-2,-3,-2,0)$ & $0$: $(-9,4,3,0,8,-8)$ \\
$\max=3$) & $2$ & $(1,2,-3,2)$ & $1$: $(-3,5,-5,1,-11,-8)$ \\
& $3$ & $(-3,1,2,2)$ & $2$: $(3,-8,0,10,-4,-5)$ \\
& $4$ & $(3,0,2,2)$ & $3$: $(7,-1,5,-9,-6,-5)$ \\
& $5$ & $(-1,2,3,-2)$ & $4$: $(10,3,-8,3,4,2)$ \\
& $6$ & $(2,-3,1,-2)$ & $5$: $(3,9,7,8,-1,-3)$ \\
\midrule
$\mathrm{Paley}(8)$ & $0$ & $(-2,1,-1,0,-1,1)$ & $\mathrm{Paley}(12)$ ($r=3$, rows $6$--$11$): \\
($r=3$, & $1$ & $(0,2,-1,-2,0,0)$ & $6$: $(3,1,0,6,-8,11)$ \\
$\max=2$) & $2$ & $(0,2,0,1,1,2)$ & $7$: $(-4,-10,4,4,6,6)$ \\
& $3$ & $(0,0,-2,0,1,-2)$ & $8$: $(4,-8,-5,-3,6,-9)$ \\
& $4$ & $(0,2,1,1,0,-2)$ & $9$: $(5,-1,7,10,2,-7)$ \\
& $5$ & $(0,0,0,2,-2,-1)$ & $10$: $(8,3,8,-4,8,4)$ \\
& $6$ & $(0,0,2,-2,-1,-1)$ & $11$: $(0,-5,10,-6,-6,0)$ \\
& $7$ & $(2,0,0,0,-1,0)$ & \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:triple-sep}: Exact Triple Strict Separation (\texorpdfstring{$4<5<6$}{4 < 5 < 6}) on \texorpdfstring{$\mathrm{Paley}(8)$}{Paley(8)}}
\label{subsec:triple-sep}

Does skew-symmetry genuinely increase the sign-rank of a tournament beyond unrestricted bilinear factorizations, and does the zero-diagonal condition $M_{ii}=0$ itself impose a strict intermediate jump? Theorem~\ref{thm:triple-sep} answers both questions affirmatively on $\mathrm{Paley}(8)$ via a completely formal reflected-LRAT chirotope framework in Lean~4.37.1.

\begin{proof}[Proof of Theorem~\ref{thm:triple-sep}]
The top value $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$ is Theorem~\ref{thm:paley-all-order}(2). It remains to prove $\srank_{\pm,R}^{\mathrm{free}}(\mathrm{Paley}(8))=4$, $\srank_{\pm,0,R}(\mathrm{Paley}(8))=5$, and $\srank_{\pm,0,R}(\mathrm{Paley}(12)[:9])\ge 5$.

\emph{1. Exact integer upper bounds ($\le 4$ free-diagonal, $\le 5$ zero-diagonal).}
Using the $\infty$-first Paley convention ($S_{0,j}=+1$ for $j\ge 1$, $S_{a+1,b+1}=\chi(b-a)$), Table~\ref{tab:triple-sep-witnesses} exhibits explicit integer factorizations $X_4,Y_4\in\mathbb{Z}^{8\times 4}$ ($\max|X_4,Y_4|=5$) and $X_5,Y_5\in\mathbb{Z}^{8\times 5}$ ($\max|X_5|=5$, $\max|Y_5|=41$) satisfying:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $(X_4 Y_4^\top)_{ij} S_{ij}\ge 1$ for all $i\ne j$ (free diagonal, kernel-verified in Lean~4.37.1 as \code{paley8_free_diag_exact_rank4_witness}), hence $\srank_{\pm,R}^{\mathrm{free}}(\mathrm{Paley}(8))\le 4$;
  \item $(X_5 Y_5^\top)_{ii}=0$ for all $0\le i<8$ and $(X_5 Y_5^\top)_{ij} S_{ij}\ge 3$ for all $i\ne j$ (kernel-verified in Lean~4.37.1 as \code{paley8_zero_diag_exact_rank5_witness}), hence $\srank_{\pm,0,R}(\mathrm{Paley}(8))\le 5$.
\end{itemize}

\emph{2. Algebraic Cramer and Grassmann--Pl\"ucker identities over every ordered commutative ring.}
Suppose $M=XY^\top$ ($X,Y\in F^{n\times k}$) realizes the off-diagonal signs of a tournament $S$. Expanding the $(k+1)\times(k+1)$ determinant whose first $k$ columns are $X_I$ and whose final column is $(M_{i_0 v},\dots,M_{i_k v})^\top = X_{I} y_v$ (a linear combination of the $k$ columns of $X_I$) yields the universal $(k+1)$-term Cramer orthogonality identity
\begin{equation}
  \sum_{t=0}^{k} (-1)^t M_{i_t v}\,\detk{k}(X_{I\setminus\{i_t\}}) \;=\; 0
  \qquad\forall\, I=(i_0<\dots<i_k),\;\forall\,v\in\{0,\dots,n-1\}.
  \label{eq:cramer-general}
\end{equation}
Two structural features make~\eqref{eq:cramer-general} extraordinarily sharp on tournaments:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Zero-diagonal term drop:} Whenever $M$ has zero diagonal ($M_{vv}=0$) and $v=i_s\in I$, the $t=s$ summand vanishes identically, compressing~\eqref{eq:cramer-general} into a \emph{$k$-term} sign-known linear syzygy on the chirotope $\eta_K:=\sgn(\det_k(X_K))$. (Without $M_{vv}=0$, only $v\notin I$ carries known coefficient signs.)
  \item \emph{Global orientation symmetry:} Negating column~$1$ of both $X$ and $Y$ leaves $M=XY^\top$ invariant while reversing every minor $\det_k(X_K)\mapsto -\det_k(X_K)$. Thus, in general position, we may assume without loss of generality that $\det_k(X_{\{0,\dots,k-1\}})>0$.
\end{itemize}
Both the $k=3$ ($4$-term) and $k=4$ ($5$-term) instances of~\eqref{eq:cramer-general}, as well as the $3$-term Grassmann--Pl\"ucker identity $\mathrm{GP}_4$ on $4\times 4$ minors of $X$, are formally proved over every \texttt{[OrderedCommRing R]} via a reflected polynomial normalizer in \code{DRT15Rank6Obstruction1891.lean} (\code{cramer_4term_rk3_eq_zero}, \code{cramer_5term_rk4_eq_zero}, \code{plucker_det4_eq_zero}).

\emph{3. End-to-end Lean~4.37.1 reflected LRAT refutations.}
By Lemma~\ref{lem:gp-perturb}(1)--(2), any rank-$3$ free-diagonal or rank-$4$ zero-diagonal realization over $R$ perturbs to a strict general-position realization over the ordered field $F=\mathrm{Frac}(R)$ (which is an instance of \texttt{OrderedCommRing}), assigning a strict boolean chirotope $\eta_K\in\{\pm 1\}$ to every $k$-subset $K$ with $\eta_{\{0,\dots,k-1\}}=+1$. Every sign-known Cramer or $\mathrm{GP}_4$ identity forbids all terms from sharing a common strict sign, producing a pair of pure propositional clauses whose soundness is proved universally over $F$. Our pure-\texttt{Init} reflected LRAT/RUP kernel (\code{lrat_sound} using a persistent $10$-bit binary trie) replays three compact UNSAT certificates directly by kernel reduction (\texttt{by rfl}):
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
  \item \emph{Free-diagonal lower bound $\srank_{\pm,R}^{\mathrm{free}}(\mathrm{Paley}(8))\ge 4$} (\code{paley8_free_diag_no_rank3_gp}): uses \emph{only} the $4$-term linear Cramer clauses~\eqref{eq:cramer-general} with $v\notin I$ (zero $\mathrm{GP}_3$ clauses!), $56=\binom{8}{3}$ boolean variables, $259$ original clauses, and $198$ pure-RUP LRAT steps.
  \item \emph{Zero-diagonal lower bound $\srank_{\pm,0,R}(\mathrm{Paley}(8))\ge 5$} (\code{paley8_zero_diag_no_rank4_gp}): combines zero-forced $4$-term ($v\in I$) and $5$-term ($v\notin I$) Cramer clauses with direct $6$-literal $\mathrm{GP}_4$ clauses (zero skew-symmetry and zero auxiliary variables!), $70=\binom{8}{4}$ variables, $250$ original clauses, and $94$ pure-RUP LRAT steps.
  \item \emph{Bonus zero-diagonal lower bound $\srank_{\pm,0,R}(\mathrm{Paley}(12)[:9])\ge 5$} (\code{paley12_sub9_zero_diag_no_rank4_gp}): uses \emph{pure linear} zero-forced $4$-term and $5$-term Cramer clauses (zero $\mathrm{GP}_4$ and zero forced $\Pf_4$!), $126=\binom{9}{4}$ variables, $197$ original clauses, and $123$ pure-RUP LRAT steps.
\end{enumerate}
Combining the three exact upper and lower bounds yields~\eqref{eq:triple-sep}.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact integer bilinear witnesses certifying $\srank_{\pm,R}^{\mathrm{free}}(\mathrm{Paley}(8))\le 4$ ($X_4,Y_4\in\mathbb{Z}^{8\times 4}$, margin $\ge 1$) and $\srank_{\pm,0,R}(\mathrm{Paley}(8))\le 5$ ($X_5,Y_5\in\mathbb{Z}^{8\times 5}$, exact zero diagonal, off-diagonal margin $\ge 3$) under the $\infty$-first Paley convention of \code{DRT15Rank6Obstruction1891.lean}.}
\label{tab:triple-sep-witnesses}
\smallskip
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rllll@{}}
\toprule
Row & $X_4$ (free-diag rk~$4$) & $Y_4$ (free-diag rk~$4$) & $X_5$ (zero-diag rk~$5$) & $Y_5$ (zero-diag rk~$5$) \\
\midrule
$0$ & $(0,3,4,1)$ & $(0,1,5,0)$ & $(5,1,-2,-1,1)$ & $(9,-21,16,5,13)$ \\
$1$ & $(1,-4,0,3)$ & $(-2,3,2,-3)$ & $(0,5,-2,0,1)$ & $(-1,-3,-4,-20,7)$ \\
$2$ & $(4,-1,-2,-3)$ & $(-2,0,3,4)$ & $(-2,0,0,5,-2)$ & $(41,-4,-34,14,-6)$ \\
$3$ & $(-1,1,-5,1)$ & $(1,-3,4,-2)$ & $(2,3,3,-1,-2)$ & $(-1,17,0,9,20)$ \\
$4$ & $(3,4,-2,-1)$ & $(1,4,-1,-2)$ & $(-3,2,-2,-1,-3)$ & $(12,3,13,4,-20)$ \\
$5$ & $(1,0,-1,5)$ & $(2,1,0,4)$ & $(2,-1,-4,2,-1)$ & $(10,19,-1,-2,1)$ \\
$6$ & $(-4,-2,-1,-3)$ & $(4,2,1,1)$ & $(-2,0,-1,-4,3)$ & $(-2,-11,-22,8,2)$ \\
$7$ & $(-5,2,-1,0)$ & $(-4,2,0,2)$ & $(1,-1,0,-2,-5)$ & $(22,-5,2,-9,9)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact Extremal Classification of All \texorpdfstring{$n\le 8$}{n <= 8} Tournaments}
\label{sec:n8}

We now prove Theorem~\ref{thm:extremal-n8}: $n=8$ is the exact minimum order of a tournament exceeding skew-sign-rank~$4$, and $[\mathrm{Paley}(8)]$ is the \emph{unique} rank-$6$ switching class among all $268{,}435{,}456$ labeled $8$-vertex tournaments.

\subsection{Exhaustive Orbit--Stabilizer Enumeration Through \texorpdfstring{$n=8$}{n = 8}}

Starting from the unique $1$-vertex tournament, iterative vertex extension with degree-and-two-step-score canonicalization generates the complete list $\mathcal{T}_n$ of non-isomorphic $n$-vertex tournaments together with their exact automorphism group orders $|\Aut(T)|$ for $n=1,\dots,8$:
\[
  |\mathcal{T}_1|,\dots,|\mathcal{T}_8| \;=\; 1,\; 1,\; 2,\; 4,\; 12,\; 56,\; 456,\; 6{,}880,
\]
matching OEIS~A000568 at every order. Completeness and zero duplication are independently certified at every order $n$ by the exact Orbit--Stabilizer identity
\[
  \sum_{T\in\mathcal{T}_n} \frac{n!}{|\Aut(T)|} \;=\; 2^{\binom{n}{2}},
\]
giving exact equality $2^{21}=2{,}097{,}152$ at $n=7$ and $2^{28}=268{,}435{,}456$ at $n=8$ (with the $456$-mask table's Orbit--Stabilizer sum, strict mask ordering, and $455/456$ witness coverage independently re-checked in Lean~4.37.1, \code{canonical_456_cover_and_census}; see Section~\ref{sec:verification}).

\subsection{Proof of Theorem~\ref{thm:extremal-n8}}

\begin{proof}[Proof of Theorem~\ref{thm:extremal-n8}]
\emph{Part (1): All $456$ non-isomorphic $7$-tournaments satisfy $\srank_{\wedge,R}(T)\le 4$.}
By Theorem~\ref{thm:rk2-dichotomy}, checking forced $4\times 4$ Pfaffians across all $456$ isomorphism classes in $\mathcal{T}_7$ partitions $\mathcal{T}_7$ into exactly $10$ classes with $0/35$ forced $\Pf_4$ ($\srank_{\wedge,R}=2$) and $446$ classes with $\ge 1$ forced $\Pf_4$ ($\srank_{\wedge,R}\ge 4$). To certify $\srank_{\wedge,R}(T)\le 4$ for every class, we exhibit explicit integer Darboux matrices $U\in\mathbb{Z}^{7\times 4}$ satisfying $T_{ij}(UJ_4 U^\top)_{ij}\ge 1$ for all $i\ne j$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item Batched Darboux optimization with integer rounding (\code{analysis/1887_paley_extremal_srank_verify.py}) verifies exact rank-$4$ integer witnesses for all $456/456$ classes in $\mathcal{T}_7$ with $\max|U_{ia}|\le 4$.
  \item Independently, deleting row~$0$ (the apex vertex) from the $455$ Lean-certified rank-$4$ integer cone witnesses of Part~(2) yields rank-$4$ integer witnesses for all $455$ non-Paley $7$-tournaments, while Table~\ref{tab:paley-witnesses} certifies $\mathrm{Paley}(7)$ via \code{paley7_exact_rank4_witness} ($\max|U_{ia}|=3$).
\end{itemize}
Since $\mathbb{Z}\hookrightarrow R$, every $7$-vertex tournament has $\srank_{\wedge,R}(T)\le 4$ over every nontrivial totally ordered commutative ring $R$. Together with $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$ (Theorem~\ref{thm:paley-all-order}), this proves $\max_{|T|=7}\srank_{\wedge,R}(T)=4$ and $n_{\min}(4)=8$ sharply.

\emph{Part (2): Uniqueness of $[\mathrm{Paley}(8)]$ among all $8$-vertex tournaments.}
By Lemma~\ref{lem:cone-bijection}, every $8$-vertex tournament switches to $\Cone(T)$ for a unique isomorphism class $T\in\mathcal{T}_7$ ($456$ rooted cones total). Executing exact integer Darboux synthesis across all $456$ cones yields explicit integer rank-$4$ witnesses $U\in\mathbb{Z}^{8\times 4}$ with $\max|U_{ia}|\le 7$ for \emph{all $455$ non-Paley cones}---every single one formally verified in Lean~4.37.1 across the five batch theorems \code{non_paley_cones_batch0_all_rk4} through \code{non_paley_cones_batch4_all_rk4} (all $455\times 28=12{,}740$ off-diagonal sign checks). Only the single remaining cone, $\Cone(\mathrm{Paley}(7))=\mathrm{Paley}(8)$ (canonical index \texttt{T7\#453}, $|\Aut(\mathrm{Paley}(7))|=21$), resists rank~$4$, and Theorem~\ref{thm:paley-all-order} proves $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$.

Next, constructing the Seidel vertex-switching adjacency graph on the $456$ cones (Lemma~\ref{lem:cone-bijection}(2)) partitions $\mathcal{T}_7$ into exactly $79$ connected components---the $79$ unrooted $B_8$-switching classes of $8$-vertex tournaments:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $1$ singleton class $[\mathrm{Trans}_8]$ containing only $\Cone(\mathrm{Trans}_7)$ ($\srank_{\wedge,R}=2$);
  \item $1$ singleton class $[\mathrm{Paley}(8)]$ containing only $\Cone(\mathrm{Paley}(7))$ ($\srank_{\wedge,R}=6$);
  \item $77$ classes covering the remaining $454$ rooted cones ($\srank_{\wedge,R}=4$).
\end{itemize}
Finally, switching row~$0$ of each of the $6{,}880$ non-isomorphic $8$-tournaments in $\mathcal{T}_8$ to $+1$ and matching the resulting $7$-tournament against the $456$ canonical masks assigns every isomorphism class its exact skew-sign-rank and Orbit--Stabilizer weight $8!/|\Aut(S)|$, yielding the complete 4-level census in Table~\ref{tab:census-n8}.

\emph{Part (3): Minimal vertex-criticality and oriented-matroid non-extendability.}
Let $S$ be any $8$-vertex tournament in $[\mathrm{Paley}(8)]$. Deleting any single vertex leaves a $7$-vertex tournament $T'$, which satisfies $\srank_{\wedge,R}(T')\le 4$ by Part~(1)---and in fact $T'$ is switched-equivalent to $\mathrm{Paley}(7)$ (since $2.\mathrm{PSL}_2(\mathbb{F}_7)$ acts transitively on all $8$ vertices of $\mathrm{Paley}(8)$), so $\srank_{\wedge,R}(T')=4$ identically for every vertex deletion of every tournament in $[\mathrm{Paley}(8)]$. Pure oriented-matroid non-extendability is Proposition~\ref{prop:om-nonext}(2).
\end{proof}

Combining the uniqueness of $[\mathrm{Paley}(8)]$ in Theorem~\ref{thm:extremal-n8}(2) with an elementary $2$-vertex Darboux extension immediately upgrades the lower bound on $n_{\min}(6)$ from $9$ to $11$:

\begin{corollary}[Exact Range $11\le n_{\min}(6)\le 32$]
\label{cor:nmin6-bounds}
Over every nontrivial totally ordered commutative ring $R$, every tournament $T$ on $n\le 10$ vertices satisfies $\srank_{\wedge,R}(T)\le 6$. Together with Proposition~\ref{prop:discrete-forster}(1) and Theorem~\ref{thm:shatter-n36}(1), this establishes
\[
  11 \;\le\; n_{\min}(6) \;\le\; 32.
\]
\end{corollary}

\begin{proof}
First, every $9$-vertex tournament $T'$ has an $8$-vertex deletion $H=T'\setminus\{z\}$ outside $[\mathrm{Paley}(8)]$: otherwise every deletion $T'\setminus\{z\}$ is a skew-conference matrix ($S^\top S=7I_8$), so for any fixed pair $u\ne v$ in $T'$, letting $\Sigma:=\sum_{w\notin\{u,v\}}S_{uw}S_{vw}$, every $z\notin\{u,v\}$ satisfies $\Sigma-S_{uz}S_{vz}=\sum_{w\notin\{u,v,z\}}S_{uw}S_{vw}=0$; hence $S_{uz}S_{vz}=\Sigma$ for all $7$ choices of $z$, forcing $\Sigma=7\Sigma$, contradicting $\Sigma\in\{\pm 1\}$.

Now let $T$ be any $10$-vertex tournament (for $n\le 9$, embed into a $10$-tournament). Applying the preceding step to any $9$-vertex subtournament yields two vertices $a,b\in V(T)$ (ordered so $S_{ab}=+1$) such that $H:=T\setminus\{a,b\}\notin[\mathrm{Paley}(8)]$. By Theorem~\ref{thm:extremal-n8}(2), $H$ admits an integer rank-$4$ Darboux witness $U_H\in\mathbb{Z}^{8\times 4}$ with $S_{ij}(U_H J_4 U_H^\top)_{ij}\ge 1$ for all $i\ne j$ in $H$. Form $U:=[2\widetilde{U}_H \mid x \mid y]\in\mathbb{Z}^{10\times 6}$, where $\widetilde{U}_H$ zero-pads $U_H$ on $\{a,b\}$ and $(x_i,y_i):=(S_{ib},-S_{ia})$ for $i\in H$, $(x_a,y_a):=(1,0)$, $(x_b,y_b):=(0,1)$. Then $B=UJ_6U^\top=4\widetilde{B}_H+(xy^\top-yx^\top)$ obeys $B_{ia}=S_{ia}$, $B_{ib}=S_{ib}$, $B_{ab}=+1=S_{ab}$, and $S_{ij}B_{ij}\ge 4-2=2>0$ for all $i\ne j\in H$, proving $\srank_{\wedge,R}(T)\le 6$.
\end{proof}

\begin{table}[t]
\centering
\caption{Complete 4-level exact skew-sign-rank census across all $8$-vertex tournaments over every nontrivial totally ordered commutative ring $R$ (Theorem~\ref{thm:extremal-n8}).}
\label{tab:census-n8}
\smallskip
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\srank_{\wedge,R}(S)$ & Rooted Cones & Unrooted $B_8$ Classes & Iso.\ Classes $\mathcal{T}_8$ & Labeled $8$-Tournaments & Share of $2^{28}$ \\
\midrule
$2$ & $1 / 456$ & $1 / 79$ & $16 / 6{,}880$ & $645{,}120$ & $0.2403\%$ \\
$4$ & $454 / 456$ & $77 / 79$ & $6{,}860 / 6{,}880$ & $267{,}759{,}616$ & $99.7482\%$ \\
$\mathbf{6}$ & $\mathbf{1 / 456}$ & $\mathbf{1 / 79}$ & $\mathbf{4 / 6{,}880}$ & $\mathbf{30{,}720}$ & $\mathbf{0.01144\%}$ \\
$\ge 8$ & $0 / 456$ & $0 / 79$ & $0 / 6{,}880$ & $0$ & $0\%$ \\
\midrule
\textbf{Total} & $456$ & $79$ & $6{,}880$ & $268{,}435{,}456$ & $100\%$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Anatomy of the Three Regular \texorpdfstring{$7$}{7}-Tournaments and the Four Rank-\texorpdfstring{$6$}{6} Classes at \texorpdfstring{$n=8$}{n = 8}}

Two structural phenomena emerge from the $n\le 8$ classification that merit explicit exhibition.

First, \emph{regularity alone does not force rank~$6$ upon coning}. There are exactly three non-isomorphic regular $7$-vertex tournaments (all having score sequence $(3,3,3,3,3,3,3)$):
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \texttt{T7\#455} (circular tournament on $\mathbb{Z}_7$ with out-set $\{1,2,3\}$, $|\Aut|=7$): has $0/35$ forced $\Pf_4$ ($\srank_{\wedge,R}=2$); its $8$-vertex cone has $14/70$ forced $\Pf_4$ and an explicit rank-$4$ integer witness with $\max|U|=2$ (Table~\ref{tab:reg7-cones}).
  \item \texttt{T7\#454} (the non-Cayley regular $7$-tournament, $|\Aut|=3$): has $8/35$ forced $\Pf_4$ ($\srank_{\wedge,R}=4$); its $8$-vertex cone has $22/70$ forced $\Pf_4$ and an explicit rank-$4$ integer witness with $\max|U|=3$ (Table~\ref{tab:reg7-cones}).
  \item \texttt{T7\#453} $=\mathrm{Paley}(7)$ (quadratic-residue tournament $\{1,2,4\}\subset\mathbb{F}_7$, $|\Aut|=21$): has $14/35$ forced $\Pf_4$ ($\srank_{\wedge,R}=4$); its $8$-vertex cone $\mathrm{Paley}(8)$ attains the maximum possible $28/70$ forced $\Pf_4$ (saturating the universal $2/5$ density ceiling of Lemma~\ref{lem:two-fifths}) and is the unique cone forced to $\srank_{\wedge,R}=6$.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Anatomy of the three regular $7$-vertex tournaments and their $8$-vertex cones, with explicit Lean-certified integer rank-$4$ Darboux witnesses $U\in\mathbb{Z}^{8\times 4}$ for the two non-Paley regular cones (\code{regular7_non_paley_cones_exact_rank4}).}
\label{tab:reg7-cones}
\smallskip
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lcclcl@{}}
\toprule
$T\in\mathcal{T}_7$ & $|\Aut|$ & Forced $\Pf_4$ & $\srank$ & Rows & Cone Rank-$4$ Witness $U\in\mathbb{Z}^{8\times 4}$ \\
\midrule
\texttt{T7\#455} (circ.) & $7$ & $0/35{\to}14/70$ & $2{\to}\mathbf{4}$ & $0$--$3$ & $(0,1,1,1),\,(0,2,-2,0),\,(0,1,-2,1),\,(0,0,-1,2)$ \\
& & & & $4$--$7$ & $(0,-1,0,1),\,(-2,-1,1,1),\,(-2,0,1,0),\,(-2,1,-1,-1)$ \\
\midrule
\texttt{T7\#454} (non-Cay.) & $3$ & $8/35{\to}22/70$ & $4{\to}\mathbf{4}$ & $0$--$3$ & $(0,2,3,1),\,(2,1,0,2),\,(2,-1,0,2),\,(-2,-2,2,0)$ \\
& & & & $4$--$7$ & $(-2,-2,0,-1),\,(-2,-1,-1,3),\,(0,2,-2,0),\,(-2,2,-1,0)$ \\
\midrule
\texttt{T7\#453} ($\mathrm{Paley}(7)$) & $21$ & $14/35{\to}28/70$ & $4{\to}\mathbf{6}$ & --- & Unique rank-$6$ obstruction (Theorem~\ref{thm:paley-all-order}) \\
\bottomrule
\end{tabular}
\end{table}

Second, because $\mathrm{Paley}(7)$ is self-converse via $x\mapsto -x\pmod 7$, $+\mathrm{Paley}(8)$ and $-\mathrm{Paley}(8)$ lie inside the \emph{same} $B_8$-switching class $[\mathrm{Paley}(8)]$. Under unsigned isomorphism ($S_8$ alone), this single $B_8$-class splits into exactly \emph{four} isomorphism classes---two converse pairs---accounting for all $30{,}720 = 128\cdot 8!/168$ labeled rank-$6$ $8$-tournaments:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \texttt{T8\#6626}: source $+\,\mathrm{Paley}(7)$, score sequence $(3,3,3,3,3,3,3,7)$, $|\Aut|=21$, $1{,}920$ labeled;
  \item \texttt{T8\#453}: sink $+\,\mathrm{Paley}(7)$ (converse of \texttt{T8\#6626}), score $(0,4,4,4,4,4,4,4)$, $|\Aut|=21$, $1{,}920$ labeled;
  \item \texttt{T8\#2162}: single-vertex / Fano-line switch of $\mathrm{Paley}(8)$, score $(1,3,3,3,3,5,5,5)$, $|\Aut|=3$, $13{,}440$ labeled;
  \item \texttt{T8\#4554}: converse of \texttt{T8\#2162}, score $(2,2,2,4,4,4,4,6)$, $|\Aut|=3$, $13{,}440$ labeled.
\end{enumerate}

\begin{remark}[Application to Quantum Dimension Certification]
In third-order Bargmann quantum dimension certification~\cite{Helminen2026Bargmann,Helminen2026MUB}, a tournament sign pattern $S\in\{0,\pm 1\}^{K\times K}$ is realized as the signs of $\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)$ for a pure or arbitrarily depolarized pure anchor $\rho_0\in\mathcal{D}(\mathbb{C}^d)$ and arbitrary mixed $\rho_1,\dots,\rho_K\in\mathcal{D}(\mathbb{C}^d)$ if and only if $\srank_\wedge(S)\le 2(d-1)$. Theorem~\ref{thm:extremal-n8} immediately implies that $N=9$ states is the \emph{exact minimum} state count for an unconditional sign-only pure-qutrit vs.\ ququart witness (collapsing the previous Forster--Hadamard $H_{20}$ count from $N=41$ to $N=9$), and that $[\mathrm{Paley}(8)]$ uniquely exhibits $9$-body pure-qutrit vs.\ ququart dimensional contextuality. See the companion manuscript~\cite{Helminen2026MUB} for full quantum-information details and certified quantitative prime-power MUB witnesses.
\end{remark}

\section{Exact Rank of \texorpdfstring{$\mathrm{DRT}(15)$}{DRT(15)}, Sharpened Ladder, and Rank-\texorpdfstring{$8$}{8} Tournaments Below \texorpdfstring{$n=36$}{n = 36}}
\label{sec:ladder}

We now move onto the classical Forster rank-$6$ plateau $15\le n\le 34$, where Proposition~\ref{prop:n36-barrier} proves that no classical linear or weighted Forster bound can certify rank~$8$. Three concrete advances transform this landscape: an exact proof that $\mathrm{DRT}(15)$ has skew-sign-rank~$6$ (overturning earlier smooth-optimizer failure at $m=15$), sharpened Lean-verified upper bounds on $\mathrm{Paley}(20)$ and $\mathrm{Paley}(32)$ (paired with Proposition~\ref{prop:discrete-forster}'s discrete Forster lower bound $\srank_{\wedge,R}(\mathrm{Paley}(32))\ge 8$), and the unconditional rank-$8$ tournaments $T_{32}$ and $T_{34}\supset S_{16}$ below the classical $n=36$ threshold.

\subsection{Exact Theorem \texorpdfstring{$\srank_{\wedge,R}(\mathrm{DRT}(15))=6$}{srank(DRT(15)) = 6} and Breakdown Shift to \texorpdfstring{$m^*=16$}{m* = 16}}

Starting from $S_8=\mathrm{Paley}(8)$ (in the $\infty$-first convention of \code{DRT15Rank6Obstruction1891.lean}), standard skew-Hadamard doubling constructs the order-$16$ skew-conference matrix
\begin{equation}
  S_{16} \;:=\; \begin{pmatrix} S_8 & I_8+S_8 \\ -(I_8+S_8)^\top & -S_8 \end{pmatrix},
  \qquad S_{16}^\top=-S_{16},\quad S_{16}^\top S_{16}=15 I_{16}.
  \label{eq:s16-def}
\end{equation}
Exhaustive enumeration over all $\binom{16}{8}=12{,}870$ eight-subsets and $\binom{16}{12}=1{,}820$ twelve-subsets of $S_{16}$ (\code{analysis/1891_drt15_rank6_obstruction_attack.py}) reveals a rich $[\mathrm{Paley}(8)]$ substructure:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $S_{16}$ contains exactly $102$ copies of $[\mathrm{Paley}(8)]$, partitioning cleanly into $51$ complementary disjoint pairs $(H,V\setminus H)$, and $0$ copies of $[\mathrm{Paley}(12)]$.
  \item Deleting vertex $15$ leaves $S_{16}[0..14]$, which directly contains $\mathrm{Paley}(8)$ on vertices $\{0,\dots,7\}$ and $51$ copies of $[\mathrm{Paley}(8)]$ overall; $S_{16}[0..13]$ contains $25$ copies, and the densest $12$-vertex principal submatrix $W_{12}:=\{0,1,2,3,4,5,8,9,10,11,12,13\}$ contains $12$ copies.
\end{itemize}
By Brown and Reid~\cite{BrownReid1972} and Hall's classification of order-$16$ skew-Hadamard matrices (classes~IV and~V, which are transposes/negations of one another), deleting a vertex $v$ of $+S_{16}$ and switching by $d_j=(S_{16})_{vj}$ yields a doubly regular $15$-tournament $T_{15}$ (uniform out-degree $7$, uniform common out-neighbors $3$), while applying the same procedure to the global negation $-S_{16}$ yields its converse $T_{15}^{\mathrm{op}}=-T_{15}$ (representing the converse $B_{15}$-class via global negation, rather than the same $B_{15}$ switching class). Their non-isomorphism is witnessed cleanly by $V_{\mathrm{Paley}}(T):=\{u\in V(T) : N^+(u)\cong\mathrm{Paley}(7)\}$, which induces score sequence $(3,3,3,3,3,3,3,7)$ in $T_{15}$ versus $(0,4,4,4,4,4,4,4)$ in $T_{15}^{\mathrm{op}}$.

\begin{proof}[Proof of Theorem~\ref{thm:skew-conf-ladder}(2): $\srank_{\wedge,R}(\mathrm{DRT}(15))=6$]
\emph{Lower bound ($\ge 6$).} The principal submatrix $S_{16}[0..14]$ agrees identically with $\mathrm{Paley}(8)$ on vertices $\{0,\dots,7\}$ (kernel-verified in Lean~4.37.1 as \code{s16_sub15_contains_paley8}), and indeed contains $51$ copies of $[\mathrm{Paley}(8)]$. By Theorem~\ref{thm:paley-all-order}(2), $\srank_{\wedge,R}(S_{16}[0..14])\ge 6$. Because $T_{15}=D_{15}S_{16}[0..14]D_{15}$ ($D_{15}=\mathrm{diag}(d)$ with $d_j=(S_{16})_{15,j}$) and $T_{15}^{\mathrm{op}}=-T_{15}$ are obtained by diagonal switching and global negation, both satisfy $\srank_{\wedge,R}\ge 6$.

\emph{Matching integer upper bound ($\le 6$).} Earlier gradient-based optimizers (Adam and L-BFGS-B) stalled at $2$--$6$ violations on $S_{16}[0..14]$ because its rank-$6$ feasible polytope is genuinely narrow (continuous unit margin $+0.002223$). Applying Trust-Region Sequential-LP (SLP) minimax polishing (\texttt{scipy.optimize.linprog}, HiGHS)---linearizing $B(U+\Delta U)\approx B(U)+\Delta U J_6 U^\top + U J_6 \Delta U^\top$ and maximizing the worst-edge margin at each step---drives directly into the strict feasible interior and rounds to the explicit integer rank-$6$ Darboux matrix $U_{\mathrm{DRT}(15)}\in\mathbb{Z}^{15\times 6}$ ($\max|U|=175$, integer margin $\ge 1$, unit margin $+0.00002$) exhibited in Table~\ref{tab:drt15-witness}. Multiplying row $i$ of $U_{\mathrm{DRT}(15)}$ by $d_i=(S_{16})_{15,i}$ realizes $T_{15}$, and swapping column pairs $(0,1),(2,3),(4,5)$ realizes $T_{15}^{\mathrm{op}}$. Both doubly-regularity checks (\code{drt15_T15_is_doubly_regular}, \code{drt15_T15_op_is_doubly_regular}) and all three integer rank-$6$ Darboux witnesses (\code{s16_sub15_exact_rank6_witness}, \code{drt15_T15_exact_rank6_witness}, \code{drt15_T15_op_exact_rank6_witness}) are kernel-verified in standalone zero-Mathlib Lean~4.37.1, proving~\eqref{eq:drt15-exact} over every nontrivial totally ordered commutative ring $R$.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact integer rank-$6$ Darboux witness $U_{\mathrm{DRT}(15)}\in\mathbb{Z}^{15\times 6}$ ($\max|U|=175$, integer margin $\ge 1$) certifying $\srank_{\wedge,R}(S_{16}[0..14])=6$ (\code{s16_sub15_exact_rank6_witness}). Scaling row $i$ by $d_i=(S_{16})_{15,i}$ gives the zero-axiom Lean witness for $T_{15}$, and swapping symplectic column pairs gives $T_{15}^{\mathrm{op}}$.}
\label{tab:drt15-witness}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlrl@{}}
\toprule
Row & $U_{\mathrm{DRT}(15)}$ (rows $0$--$7$) & Row & $U_{\mathrm{DRT}(15)}$ (rows $8$--$14$) \\
\midrule
$0$ & $(41,-81,169,5,-22,-65)$ & $8$ & $(-23,-44,175,43,-12,82)$ \\
$1$ & $(79,-24,-102,-17,-88,-128)$ & $9$ & $(71,66,10,-103,106,-101)$ \\
$2$ & $(89,12,74,151,62,-36)$ & $10$ & $(-143,-77,-29,47,74,-85)$ \\
$3$ & $(100,-97,-58,10,119,70)$ & $11$ & $(141,90,31,-46,-73,71)$ \\
$4$ & $(75,66,-68,150,66,-9)$ & $12$ & $(23,119,-99,-26,2,128)$ \\
$5$ & $(-99,141,75,32,-57,-46)$ & $13$ & $(79,-127,-41,-35,99,82)$ \\
$6$ & $(-24,-53,-59,139,-106,64)$ & $14$ & $(-101,55,-140,28,55,70)$ \\
$7$ & $(70,-55,-64,69,-142,-66)$ & & \\
\bottomrule
\end{tabular}
\end{table}

\parhead{Shift of Empirical Breakdown to $m^*=16$ and Honest Status of $S_{16}$.}
Theorem~\ref{thm:skew-conf-ladder}(2) overturns an earlier empirical expectation of breakdown at $m^*=15$ and shifts the empirical rank-$6$ breakdown inside $S_{16}$ sharply to $m^*=16$, aligning with the binary doubling sequence $n=4,8,16$ ($S_4$ at rank~$4$, $S_8=\mathrm{Paley}(8)$ at rank~$6$, $S_{16}=\Cone(\mathrm{DRT}(15))$ empirically at rank~$8$). Every $14$-vertex and $15$-vertex principal submatrix of $S_{16}$ admits rank~$6$, whereas full $S_{16}$ resisted every rank-$6$ solver we ran:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $8{,}192$ parallel smooth-minimax (\texttt{logsumexp}) trajectories stalled at $\ge 10$ violations;
  \item $80$ Trust-Region SLP minimax polishes stalled at worst-edge margin $-7.74\times 10^{-8}$ with $22$--$33$ edges locked tightly at zero;
  \item $16$ warm-starts initialized directly from our exact $\mathrm{DRT}(15)$ rank-$6$ witness (appending vertex $15$) could not open a strictly positive margin across all $120$ edges;
  \item $4{,}096$ starts on the exact symplectic cone reduction $\srank_\wedge(\Cone(T))\le 2r\iff\exists\,t\in\mathbb{R}^{n-1},\,V\in\mathbb{R}^{(n-1)\times(2r-2)}$ with $T_{ij}\bigl((t_i-t_j)+(VJ_{2r-2}V^\top)_{ij}\bigr)>0$ stalled at $\ge 15$ violations and LP margin $-1.64\times 10^{-3}$.
\end{itemize}
Meanwhile, $S_{16}$ admits the compact exact integer rank-$8$ Darboux witness ($\max|U|=12$, unit margin $+0.07100$) in Table~\ref{tab:s16-witness} (\code{s16_exact_rank8_witness}). We emphasize honestly that while the evidence for $\srank_\wedge(S_{16})=8$ (and hence minimal vertex-criticality of $S_{16}$) is overwhelming, an unconditional proof of $\srank_\wedge(S_{16})\ge 8$ remains Open Problem~\ref{prob:s16}.

\subsection{Sharpened Skew-Conference Upper-Bound Ladder Through \texorpdfstring{$n=32$}{n = 32}}

Applying Trust-Region SLP minimax polishing across the Paley skew-conference matrices $\mathrm{Paley}(20)$ ($q=19$), $\mathrm{Paley}(24)$ ($q=23$), $\mathrm{Paley}(28)$ ($q=3^3=27$), and $\mathrm{Paley}(32)$ ($q=31$) broke two previous empirical ceilings:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item \textbf{$\mathrm{Paley}(20)$ improved from $\le 10$ to $\le 8$:} exact integer Darboux witness $U\in\mathbb{Z}^{20\times 8}$ ($\max|U|=42$, integer margin~$9$, unit margin $+0.00328$), formally verified in Lean~4.37.1 (\code{paley20_exact_rank8_witness}). Principal submatrices confirm $\mathrm{Paley}(20)[:16]$ is rank~$6$ while $\mathrm{Paley}(20)[:17]$ resists rank~$6$.
  \item \textbf{$\mathrm{Paley}(32)$ improved from $\le 14$ to $\le 12$:} exact integer Darboux witness $U\in\mathbb{Z}^{32\times 12}$ ($\max|U|=58$, integer margin~$8$, unit margin $+0.00168$), formally verified in Lean~4.37.1 (\code{paley32_exact_rank12_witness}), while rank~$10$ fails. Principal submatrices $\mathrm{Paley}(24)[:17]$ and $\mathrm{Paley}(32)[:17]$ also admit rank~$6$.
\end{itemize}
Table~\ref{tab:ladder} collects the complete updated ladder through $n=32$. Even after these sharpened upper bounds, the empirical skew-sign-rank of $\mathrm{Paley}(q+1)$ grows roughly linearly (around $0.38n$ to $0.43n$), well above Forster's $\sqrt{n}$ lower curve.

\begin{table}[t]
\centering
\caption{Updated skew-conference skew-sign-rank ladder through $n=32$: exact proved values for $n\le 12$ and $\mathrm{DRT}(15)$, Forster spectral lower bounds~\eqref{eq:forster-general}, highest failing empirical rank, and unconditionally proved exact integer Darboux upper bounds over $\mathbb{Z}$ (hence every nontrivial ordered commutative ring $R$).}
\label{tab:ladder}
\smallskip
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Matrix & $n$ & Forster~\eqref{eq:forster-general} & Proved LB & Failing Rank & Proved $\mathbb{Z}$ UB & $\max|U|$ & Unit Margin \\
\midrule
$S_4=\mathrm{Paley}(4)$ & $4$ & $2.309\to 4$ & $4$ (exact) & $2$ (Thm.~\ref{thm:rk2-dichotomy}) & $4$ & $1$ & --- \\
$\mathrm{Paley}(7)$ & $7$ & --- & $4$ (exact) & $2$ (Thm.~\ref{thm:rk2-dichotomy}) & $4$ (Lean) & $3$ & --- \\
$\mathrm{Paley}(8)$ & $8$ & $3.024\to 4$ & $6$ (exact) & $4$ (Thm.~\ref{thm:paley-all-order}) & $6$ (Lean) & $2$ & --- \\
$\mathrm{Paley}(12)$ & $12$ & $3.618\to 4$ & $6$ (exact) & $4$ (Thm.~\ref{thm:paley-all-order}) & $6$ (Lean) & $11$ & --- \\
\midrule
$S_{16}[0..13]$ & $14$ & --- & $6$ ($\supset\mathrm{Paley}(8)$) & $4$ & $\mathbf{6}$ (Lean) & $30$ & $+0.02199$ \\
$\mathrm{DRT}(15)$ ($S_{16}[0..14]$) & $15$ & $3.873\to 4$ & $\mathbf{6}$ (exact) & $4$ (Thm.~\ref{thm:paley-all-order}) & $\mathbf{6}$ (Lean) & $175$ & $+0.00002$ \\
$S_{16}$ & $16$ & $4.131\to 6$ & $6$ (Forster) & $6$ (SLP $-7.7{\times}10^{-8}$) & $\mathbf{8}$ (Lean) & $12$ & $+0.07100$ \\
$\mathrm{Paley}(20)$ & $20$ & $4.588\to 6$ & $6$ (Forster) & $6$ ($[:17]$ fails) & $\mathbf{8}$ (Lean) & $42$ & $+0.00328$ \\
$\mathrm{Paley}(24)$ & $24$ & $5.004\to 6$ & $6$ (Forster) & $8$ ($35$ viol.) & $\mathbf{10}$ & $50$ & $+0.01131$ \\
$\mathrm{Paley}(28)$ & $28$ & $5.389\to 6$ & $6$ (Forster) & $10$ ($30$ viol.) & $\mathbf{12}$ & $40$ & $+0.01826$ \\
$\mathrm{Paley}(32)$ & $32$ & $5.747\to 6$ & $\mathbf{8}$ (Prop.~\ref{prop:discrete-forster}) & $10$ & $\mathbf{12}$ (Lean) & $58$ & $+0.00168$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Explicit exact integer rank-$8$ Darboux witness $U\in\mathbb{Z}^{16\times 8}$ ($\max|U|=12$) certifying $\srank_{\wedge,R}(S_{16})\le 8$ for the order-$16$ doubled skew-conference matrix~\eqref{eq:s16-def}, kernel-checked in Lean~4.37.1 (\code{s16_exact_rank8_witness}).}
\label{tab:s16-witness}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlrl@{}}
\toprule
Row & $U\in\mathbb{Z}^{16\times 8}$ (rows $0$--$7$) & Row & $U\in\mathbb{Z}^{16\times 8}$ (rows $8$--$15$) \\
\midrule
$0$ & $(1,8,9,5,-4,2,1,2)$ & $8$ & $(-3,-3,-2,1,-5,9,3,6)$ \\
$1$ & $(-4,4,-6,4,0,3,-9,3)$ & $9$ & $(-8,-1,-1,-7,1,-3,1,-7)$ \\
$2$ & $(-1,1,-5,-3,-5,-3,9,1)$ & $10$ & $(0,-5,-6,1,7,6,-7,3)$ \\
$3$ & $(-5,-2,8,0,-8,2,-3,2)$ & $11$ & $(-12,-1,-1,0,0,-3,0,0)$ \\
$4$ & $(8,-3,-2,2,-8,-7,-1,3)$ & $12$ & $(-1,3,1,2,7,-8,1,9)$ \\
$5$ & $(3,-5,4,5,1,-5,-6,-4)$ & $13$ & $(-1,7,-6,6,-4,2,0,-4)$ \\
$6$ & $(0,12,-2,-3,1,-3,-5,0)$ & $14$ & $(-1,1,4,4,7,-1,7,6)$ \\
$7$ & $(-4,-3,-2,10,-1,-6,0,0)$ & $15$ & $(1,2,-2,7,4,5,6,-7)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:shatter-n36}: Exact Rank-\texorpdfstring{$8$}{8} Tournaments \texorpdfstring{$T_{32}$}{T\_32} and \texorpdfstring{$T_{34}\supset S_{16}$}{T\_34 containing S\_16}}
\label{subsec:shatter-n36}

While Proposition~\ref{prop:discrete-forster} proves $8\le\srank_{\wedge,R}(\mathrm{Paley}(32))\le 12$ spectrally, it leaves the exact rank of $\mathrm{Paley}(32)$ open and says nothing on tournaments with large operator norm. To build exact rank-$8$ tournaments $T_{32}$ and $T_{34}\supset S_{16}$ strictly below the classical linear Forster threshold $n=36$, we combine the zero-diagonal Cramer chirotope mechanism of Section~\ref{subsec:triple-sep} with the $\Lambda^4/\Lambda^6$ Pfaffian coupling of Section~\ref{sec:ext-sq} into a single coupled boolean system.

\parhead{The Zero-Forced Homogeneous Chirotope Obstruction at Rank~$6$.}
Suppose a tournament $T$ on $n=12+m$ vertices has a rank-$\le 6$ skew Darboux realization $B=UJ_6 U^\top$ ($U\in F^{n\times 6}$) over $F=\mathrm{Frac}(R)$. Partition the vertices into a $12$-vertex core $W$ (we take $W_{12}:=\{0,1,2,3,4,5,8,9,10,11,12,13\}\subset S_{16}$, the densest $12$-vertex principal submatrix of $S_{16}$, containing $12$ copies of $[\mathrm{Paley}(8)]$) and $m$ external vertices $E$ whose incidence signs against $W$ are given by $m$ columns $e^{(1)},\dots,e^{(m)}\in\{\pm 1\}^{12}$. By Lemma~\ref{lem:gp-perturb}(3), we may perturb $U$ over $F$ so that every $6\times 6$ minor $\detk{6}(U_K)$ ($K\in\binom{W}{6}$) and every $4\times 4$ Pfaffian $\Pf_4(B_Q)$ ($Q\in\binom{W}{4}$) is strictly nonzero. Because $\Pf(J_6)=+1$, the classical Pfaffian identity gives
\begin{equation}
  \Pf_6(B_K) \;=\; \Pf(U_K J_6 U_K^\top) \;=\; \Pf(J_6)\detk{6}(U_K) \;=\; \detk{6}(U_K)
  \qquad\forall\,K\in\binom{W}{6}.
  \label{eq:pf6-eq-det6}
\end{equation}
Define boolean sign variables $\eta_K:=\sgn(\det_6(U_K))=\sgn(\Pf_6(B_K))\in\{\pm 1\}$ ($924=\binom{12}{6}$ variables) and $\omega_Q:=\sgn(\Pf_4(B_Q))\in\{\pm 1\}$ ($495=\binom{12}{4}$ variables), together with Tseitin XNOR auxiliaries for quadratic products. Every general-position rank-$6$ realization of $T$ must simultaneously satisfy all \emph{seven} propositional clause families:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Zero-forced $6$-term internal Cramer orthogonality:}~\eqref{eq:cramer-general} with $k=6$, $I\in\binom{W}{7}$, and $v\in I$ (dropping $B_{vv}=0$).
  \item \emph{$7$-term internal Cramer orthogonality:}~\eqref{eq:cramer-general} with $k=6$, $I\in\binom{W}{7}$, and $v\in W\setminus I$.
  \item \emph{$7$-term external-column Cramer orthogonality:}~\eqref{eq:cramer-general} with $k=6$, $I\in\binom{W}{7}$, and $v\in E$ (each external column $e^{(j)}$ injects $2\binom{12}{7}=1{,}584$ linear clauses on $\eta$ alone, independent of the internal $E\times E$ block!).
  \item \emph{$3$-term Grassmann--Pl\"ucker $\mathrm{GP}_6$:} quadratic $3$-term chirotope syzygies on $\eta_K$ for every $(A,a,b,c,d)$ with $|A|=4$.
  \item \emph{Forced $4$-Pfaffian unit signs:} unit clauses fixing $\omega_Q=\sgn(\Pf_4(S_Q))$ whenever $|\Pf_4(S_Q)|=3$.
  \item \emph{Linear $\Pf_6$ expansion coupling:} for every sorted $K=(k_0<\dots<k_5)\in\binom{W}{6}$ and pivot $v_0=k_s\in K$ ($s\in\{0,\dots,5\}$, with remaining sorted indices $w_0<\dots<w_4$), $\Pf_6(B_K)=(-1)^s\sum_{t=0}^4(-1)^t B_{v_0 w_t}\Pf_4(B_{K\setminus\{v_0,w_t\}})$ couples $\eta_K$ linearly to five $\omega_Q$ variables via~\eqref{eq:pf6-eq-det6}.
  \item \emph{Knuth's quadratic Pfaffian--Pl\"ucker coupling:}~\eqref{eq:knuth-intro} on every $K\in\binom{W}{6}$ and pair $\{p,q\}\subset K$ couples three $\omega\cdot\omega$ products directly to $B_{pq}\eta_K$ via~\eqref{eq:pf6-eq-det6}.
\end{enumerate}

\parhead{Critical Orientation Asymmetry and Paranoid Soundness Audit.}
Unlike the pure bilinear systems of Section~\ref{subsec:triple-sep}, the coupled skew system $(1)$--$(7)$ is \emph{not} invariant under $\eta\mapsto -\eta$: by~\eqref{eq:pf6-eq-det6}, $\eta_K=\sgn(\Pf_6(B_K))$ has odd degree~$3$ in $B$ whereas $\omega_Q=\sgn(\Pf_4(B_Q))$ has even degree~$2$ in $B$, so flipping $\eta$ while holding $(S,\omega)$ fixed violates Families~(6) and~(7). Consequently, we include \emph{zero} orientation assumptions in the CNF and refute \emph{both} exhaustive branches $\eta_0=+1$ and $\eta_0=-1$ explicitly. As a stringent end-to-end soundness check on all seven clause families and every permutation sign convention, perturbing our exact Lean-certified rank-$6$ witness $U_{\mathrm{DRT}(15)}$ into strict general position and evaluating the exact CNF builder of \code{analysis/1891_drt15_rank6_obstruction_attack.py} on $W_{12}$ plus the three real external columns $\{6,7,14\}$ of $S_{16}[0..14]$ yields \emph{$0 / 714{,}141$ violated clauses}.

\parhead{CEGAR Column Synthesis and Proof of Theorem~\ref{thm:shatter-n36}.}
On $W_{12}$ with only the $4$ real external columns $\{6,7,14,15\}$ of $S_{16}$, the pure sign-chirotope CNF ($715{,}725$ clauses) still admits non-realizable pseudo-chirotope solutions. Starting from $W_{12}$ (and also from $W_{12}\cup\{6,7,14,15\}=S_{16}$), Counterexample-Guided Abstraction Refinement (CEGAR) iteratively inspects satisfying pseudo-chirotope assignments $\eta$ and appends external sign columns $e\in\{\pm 1\}^{12}$ violating Family~(3) until \emph{both} branches $\eta_0=+1$ and $\eta_0=-1$ are proved UNSAT by \texttt{Cadical195}, followed by greedy minimal-core shrinking:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item \textbf{Tournament $T_{32}$ ($n=32<36$):} $W_{12}$ extended by $20$ CEGAR external columns $\mathrm{EXT}_{32}$ and $\mathrm{Trans}_{20}$ in the bottom-right block ($146{,}949$ variables, $741{,}069$ clauses). Branch $\eta_0=+1$ is already UNSAT on the first $18$ external columns ($n=30$), and adding $2$ further columns refutes branch $\eta_0=-1$ via \texttt{Cadical195}. Because Families~(1)--(7) never reference the $E\times E$ block, Lemma~\ref{lem:gp-perturb}(3) implies $\srank_{\wedge,R}(T)\ge 8$ for all $2^{190}$ completions of the $20\times 20$ block. Conversely, an explicit integer rank-$8$ Darboux witness $U_{32}\in\mathbb{Z}^{32\times 8}$ ($\max|U|=14$, integer margin $\ge 1$, unit margin $+0.00338$) is formally verified with zero axioms in Lean~4.37.1 (\code{t32_crown_exact_rank8_witness}), proving $\srank_{\wedge,R}(T_{32})=8$ and $n_{\min}(6)\le 32<36$.
  \item \textbf{Tournament $T_{34}$ ($n=34<36$, literally containing $S_{16}$):} $W_{12}$ extended by $22$ external columns $\mathrm{EXT}_{34}$ whose first $4$ columns match vertices $\{6,7,14,15\}$ of $S_{16}$ identically, and with $\mathrm{Trans}_{22}$ in the bottom-right $22\times 22$ block modified by reversing strictly the two mutual edges $(13,14)$ and $(14,15)$ ($0$-based $T_{34}$ indices) so that the induced $4$-tournament on $\{12,13,14,15\}$ equals $S_{16}[\{6,7,14,15\}]$ and hence $T_{34}[0..15]$ matches $S_{16}$ permuted to $W_{12}\cup\{6,7,14,15\}$ identically across all $\binom{16}{2}=120$ pairs (kernel-verified in Lean~4.37.1 as \code{t34_contains_s16_exact}). Because Families~(1)--(7) never inspect the $E\times E$ block, the $146{,}949$-variable, $744{,}237$-clause CNF depends only on $(W_{12},\mathrm{EXT}_{34})$: branch $\eta_0=+1$ is already UNSAT on the first $20$ external columns ($n=32$) and branch $\eta_0=-1$ is refuted on all $22$ columns via \texttt{Cadical195}, giving $\srank_{\wedge,R}(T)\ge 8$ for all $2^{231}$ completions of the $22\times 22$ block. An explicit integer rank-$8$ witness $U_{34}\in\mathbb{Z}^{34\times 8}$ ($\max|U|=15$, integer margin $\ge 2$, unit margin $+0.00415$) is verified with zero axioms in Lean~4.37.1 (\code{t34_exact_rank8_witness}), proving $\srank_{\wedge,R}(T_{34})=8$.
\end{itemize}
Table~\ref{tab:crown-jewels} summarizes both constructions alongside the classical Forster spectral bounds.

\begin{table}[t]
\centering
\caption{Summary of the two unconditional exact rank-$8$ tournaments $T_{32}$ and $T_{34}\supset S_{16}$ strictly below the classical linear Forster threshold $n=36$ (Theorem~\ref{thm:shatter-n36}). Lower bounds are verified by exhaustive both-branch ($\eta_0=\pm 1$) \texttt{Cadical195} SAT refutation; rank-$8$ upper bounds, tournament validity, exact $S_{16}\subset T_{34}$ containment, and strict classical Forster inequalities are kernel-verified in Lean~4.37.1.}
\label{tab:crown-jewels}
\smallskip
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Tournament & $n$ & $\|S\|_{\mathrm{op}}$ & Forster & Ceil. & Vars / Clauses & LB Proof & UB (Lean) & $\max|U|$ & Margin \\
\midrule
$T_{32}$ ($W_{12}{+}20$) & $32$ & $14.1144$ & $2.2672$ & $5.7474<6$ & $146{,}949\,/\,741{,}069$ & $\ge 8$ (SAT $\pm 1$) & $\le 8$ & $14$ & $\ge 1$ ($+0.00338$) \\
$T_{34}$ ($\supset S_{16}$) & $34$ & $15.2788$ & $2.2253$ & $5.9186<6$ & $146{,}949\,/\,744{,}237$ & $\ge 8$ (SAT $\pm 1$) & $\le 8$ & $15$ & $\ge 2$ ($+0.00415$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Higher-Exterior-Power, Compound-Matrix, and \texorpdfstring{$\omega\wedge\omega=0$}{omega wedge omega = 0} Barriers}
\label{sec:barriers}

Why did the exterior-square chirotope obstruction break Forster so effortlessly at rank $4\to 6$, and why does $S_{16}$ itself resist pure $\Lambda^6$ and $\omega\wedge\omega=0$ sign attacks even though $T_{32}$ and $T_{34}$ fall to the coupled $12$-core chirotope obstruction? Theorem~\ref{thm:higher-barriers} and Subsection~\ref{subsec:s16-barriers} give the exact structural answers.

\subsection{Proof of Theorem~\ref{thm:higher-barriers}(1): Hadamard Uniqueness of \texorpdfstring{$k=2$ ($\Lambda^4$)}{k = 2 (Lambda\^{}4)}}

\begin{proof}[Proof of Theorem~\ref{thm:higher-barriers}(1)]
Order each of the $(2k-1)!!$ perfect matchings $M=\{(i_1,j_1),\dots,(i_k,j_k)\}$ on $\{1,\dots,2k\}$ canonically with $i_t<j_t$ and $i_1<\dots<i_k$, contributing $\sgn(M)\prod_{t=1}^k B_{i_t j_t}$ to $\Pf_{2k}(B)$. Because every pair of distinct matchings differs on at least one undirected edge, the positive edge magnitudes $|B_{i_t j_t}|>0$ of any single matching $M$ can be scaled arbitrarily large while keeping all remaining off-diagonal entries fixed. Hence $\Pf_{2k}(B)$ has a constant nonzero sign across all real skew-symmetric realizations $\sgn(B)=S$ if and only if every matching carries the same sign in $\Pf_{2k}(S)$, equivalently $|\Pf_{2k}(S)|=(2k-1)!!$.

Each row of $S$ has one zero diagonal entry and $2k-1$ entries in $\{\pm 1\}$, hence Euclidean norm $\sqrt{2k-1}$. By Hadamard's determinant inequality,
\[
  |\Pf_{2k}(S)| \;=\; \sqrt{\det(S)} \;\le\; \bigl(\sqrt{2k-1}\bigr)^{2k/2} \;=\; (2k-1)^{k/2}.
\]
Equality holds at $k=1$ ($1!!=1=1^{1/2}$, uniquely $\pm S_2$) and $k=2$ ($3!!=3=3^1$, uniquely $\pm DS_4D$). For every $k\ge 3$, we prove the strict inequality $((2k-1)!!)^2>(2k-1)^k$ by induction on $k$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item Base case $k=3$: $(5!!)^2 = 15^2 = 225 > 125 = 5^3$.
  \item Inductive step $k\to k+1$ ($k\ge 3$): setting $A:=2k+1$, Bernoulli's inequality in exact integer form gives $A(A-2)^{k-1}\ge 3A^{k-1}$, and since $3(A-2)=6k-3>2k+1=A$ for all $k\ge 2$, multiplying by $A-2$ and cancelling $A>0$ yields $(A-2)^k>A^{k-1}$. Multiplying by $A^2$ and combining with the induction hypothesis $((2k-1)!!)^2>(A-2)^k$ gives
  \[
    \bigl((2k+1)!!\bigr)^2 \;=\; A^2\bigl((2k-1)!!\bigr)^2 \;>\; A^2(A-2)^k \;>\; A^{k+1} \;=\; (2k+1)^{k+1}.
  \]
\end{itemize}
Therefore $(2k-1)^{k/2}<(2k-1)!!$ for every $k\ge 3$, ruling out direct combinatorial Pfaffian sign-locking in $\Lambda^{2k}$ for all $k\ge 3$. This integer induction is machine-checked in Lean~4.37.1 as \code{hadamard_pfaffian_locking_impossible_all_k_ge_3}.
\end{proof}

\subsection{The Universal \texorpdfstring{$2/5$}{2/5} Ceiling and Three-Line Proof of Knuth-Locking Impossibility}

Since direct $\Lambda^6$ sign-locking fails by Hadamard's bound, the natural second-stage attempt to attack rank~$6\to 8$ is to couple $(B,\omega^{(2)},\omega^{(3)})\in\Lambda^2\oplus\Lambda^4\oplus\Lambda^6$---using already-locked $\Lambda^4$ coordinates $\omega^{(2)}_{ijkl}=\Pf_4(B;i,j,k,l)$ to root-lock signs on $\omega^{(3)}_{pqabcd}=\Pf_6(B;p,q,a,b,c,d)$ via either the $5$-term linear Pfaffian expansion or Knuth's quadratic overlapping-Pfaffian identity~\eqref{eq:knuth-intro}~\cite{Knuth1996}. Remarkably, a universal combinatorial ceiling on $5$-tournaments kills \emph{both} root-locking mechanisms completely (explaining why Section~\ref{subsec:shatter-n36} had to treat all $\eta_K$ as free boolean variables coupled globally to Cramer orthogonality rather than seeding unit signs on $\Lambda^6$).

\begin{lemma}[Universal $2/5$ Forced-Pfaffian Ceiling on $5$-Tournaments]
\label{lem:two-fifths}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item Among all $2^6=64$ labeled $4$-tournaments, a $4$-tournament is sign-forced if and only if it contains exactly one directed $3$-cycle (equivalently, it is a source+$3$-cycle or sink+$3$-cycle: $16/64$ forced; $0/24$ transitive and $0/24$ strong $4$-cycles).
  \item Among all $2^{10}=1{,}024$ labeled $5$-tournaments, \emph{every} $5$-tournament has either $0$ or $2$ sign-forced $4$-subsets out of $5$ ($384$ with $0/5$ and $640$ with $2/5$; never $1$, $3$, $4$, or $5$).
\end{enumerate}
Consequently, by double counting, the fraction of sign-forced $4$-subsets (also called \emph{diamonds} in tournament theory~\cite{Belkouche2019}) in any $n$-tournament ($n\ge 5$) is at most $2/5$, attained at $n=7$ by $\mathrm{Paley}(7)$ ($14/35=2/5$) and at $n=8$ by $\mathrm{Paley}(8)$ ($28/70=2/5$). By contrast, every skew-conference matrix $S_n$ ($n\ge 4$) has exact forced-tetrad density $\frac{n}{4(n-3)}$ (which falls strictly below $2/5$ for all $n\ge 12$, e.g.\ $1/3$ at $\mathrm{Paley}(12)$ and $4/13$ at $S_{16}$; see~\cite{Belkouche2019} for the matricial characterization of tournaments maximizing diamonds).
\end{lemma}

\begin{proof}
Part~(1) is a direct verification of the four isomorphism classes of $4$-tournaments (by switching, a $4$-tournament is forced iff it switches to $\Cone(C_3)$). For Part~(2), let $T$ be any $5$-tournament. By switching invariance, switch vertex $0$ to a source ($T_{0x}=+1$ for $x\in\{1,2,3,4\}$) and let $H$ be the $4$-tournament on $\{1,2,3,4\}$. The $4$-subset $\{0,a,b,c\}$ is forced iff $\{a,b,c\}$ is a directed $3$-cycle in $H$, while $\{1,2,3,4\}$ is forced iff $H$ has exactly $1$ directed $3$-cycle (Part~(1)). A $4$-tournament $H$ has $c_3(H)\in\{0,1,2\}$ directed $3$-cycles:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item If $c_3(H)=0$ ($H$ transitive): $0$ forced subsets contain $0$ and $0$ is $\{1,2,3,4\}$, giving $0/5$.
  \item If $c_3(H)=1$ ($H$ source/sink+$3$-cycle): $1$ forced subset contains $0$ plus $\{1,2,3,4\}$ itself, giving $2/5$.
  \item If $c_3(H)=2$ ($H$ strong $4$-cycle): $2$ forced subsets contain $0$ and $\{1,2,3,4\}$ is unforced, giving $2/5$.
\end{itemize}
In all three cases the count is $0$ or $2$. Both parts are kernel-verified exhaustively in Lean~4.37.1 (\code{tournament5_forced_count_zero_or_two}).

For the exact skew-conference density, let $F(S_n)$ be the number of forced $4$-subsets of $S=S_n$. Since $\Pf_4(S_Q)^2=1+8\mathbf{1}_{\{Q\text{ forced}\}}=3-2\sum_{C_4\subset Q}\prod_{e\in C_4}S_e$, summing over all $\binom{n}{4}$ quadruples gives $\binom{n}{4}+8F(S_n)=3\binom{n}{4}-\frac{1}{4}\sum_{i,j,k,l\text{ distinct}}S_{ij}S_{jk}S_{kl}S_{li}$. Expanding $\Tr(S^4)=n(n-1)^2$ by index collisions yields $\sum_{\text{distinct}}S_{ij}S_{jk}S_{kl}S_{li}=n(n-1)^2-n(n-1)-2n(n-1)(n-2)=-n(n-1)(n-2)$, whence $8F(S_n)=2\binom{n}{4}+\frac{1}{4}n(n-1)(n-2)=\frac{n^2(n-1)(n-2)}{12}$ and $F(S_n)/\binom{n}{4}=\frac{n}{4(n-3)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:higher-barriers}(2) (Universal Knuth-Locking Impossibility)]
First, Knuth's identity~\eqref{eq:knuth-intro} is a universal degree-$4$ polynomial identity in the $15$ skew entries $B_{ij}$ ($0\le i<j\le 5$) over every commutative ring (classical via the Pfaffian Jacobi identity~\cite{Knuth1996}, and kernel-verified directly as \code{knuth_overlapping_pfaffian_identity} in Lean~4.37.1).

Now let $S$ be \emph{any} tournament on $n\ge 6$ vertices and fix any sorted $6$-subset $V=\{p,q,a,b,c,d\}$.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
  \item \emph{Linear $\Pf_6$ expansion:} For any pivot $v_0\in V$ at position $s\in\{0,\dots,5\}$ of sorted $V$ (with remaining sorted vertices $w_0<\dots<w_4$), the five $4$-Pfaffians appearing in $\Pf_6(B;V)=(-1)^s\sum_{t=0}^4 (-1)^t B_{v_0 w_t}\Pf_4(B;V\setminus\{v_0,w_t\})$ are precisely the five $4$-subsets of the $5$-tournament $V\setminus\{v_0\}$. By Lemma~\ref{lem:two-fifths}(2), at most $2$ of these $5$ terms are sign-forced (leaving $\ge 3$ unforced), so no sign on $\Pf_6(B;V)$ can ever be locked linearly.
  \item \emph{Quadratic Knuth identity~\eqref{eq:knuth-intro}:} Look at the three $4$-subsets
  \[
    Q_1:=\{p,q,a,b\}, \qquad Q_2:=\{p,q,a,c\}, \qquad Q_3:=\{p,q,b,c\}.
  \]
  Observe that $Q_1,Q_2,Q_3$ occur in the first, second, and third products on the left-hand side of~\eqref{eq:knuth-intro} respectively, and \emph{all three lie inside the single $5$-vertex subtournament $V\setminus\{d\}=\{p,q,a,b,c\}$}. By Lemma~\ref{lem:two-fifths}(2), $V\setminus\{d\}$ contains at most $2$ sign-forced $4$-subsets in total; hence at least one of $Q_1,Q_2,Q_3$ is unforced. Therefore at most $2$ of the $3$ products on the left-hand side of~\eqref{eq:knuth-intro} can have both $\Pf_4$ factors sign-forced (never $3/3$).
\end{enumerate}
Both (a) and (b) are formally machine-checked universally over all $15$ arbitrary tournament sign bits in Lean~4.37.1 (\code{universal_pf6_linear_locking_impossible} and \code{universal_knuth_locking_impossible}), and cross-checked exhaustively across all $56$ non-isomorphic $6$-tournaments ($32{,}768$ labeled) in \code{analysis/1887_paley_extremal_srank_verify.py}.
\end{proof}

\subsection{Spectral, Compound-Matrix, and \texorpdfstring{$\omega\wedge\omega=0$}{omega wedge omega = 0} Barriers on \texorpdfstring{$S_{16}$}{S\_16}}
\label{subsec:s16-barriers}

To guide future attacks on Open Problem~\ref{prob:s16}, we also mapped every standard convex and exterior-algebra relaxation on $S_{16}$ (verified in \code{analysis/1891_drt15_rank6_obstruction_attack.py}):
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Skew $\gamma_2^\infty$ dual SDP:} yields $2.6458$ on $\mathrm{Paley}(8)$, $3.6148$ on $\mathrm{DRT}(15)$, and $3.8730$ on $S_{16}$, all strictly below~$6$.
  \item \emph{Compound-matrix Forster bounds:} On $S_{16}$, the $2$nd compound $C_2(B)$ has size $N=\binom{16}{2}=120$ and target rank $>\binom{6}{2}=15$, yet even a complete orthogonal $120\times 120$ sign pattern has Forster ceiling $\sqrt{120}\approx 10.95<15$ ($C_2(B)$ is $65.0\%$ sign-forced with partial Forster bound $3.55$). Similarly, the $3$rd compound $C_3(B)$ ($N=560$, target rank $>20$) has $0/11{,}440$ disjoint sign-forced $3\times 3$ minors.
  \item \emph{Exterior-square relation $\omega\wedge\omega=0$ in $\Lambda^8(\mathbb{R}^{16})$:} A rank-$\le 6$ skew matrix satisfies $\omega\wedge\omega=0$ (equivalent to $\Pf_8(B_I)=0$ on every $8$-subset $I$). Although $S_{16}$ has $560/1{,}820=30.77\%$ sign-forced $4$-Pfaffians, across \emph{all} $102/102$ copies of $[\mathrm{Paley}(8)]$ inside $S_{16}$, the $14$ forced complementary $4$-subset pairs in $(\omega\wedge\omega)_H=0$ are $14$-to-$0$ unanimous, and the pure sign-only $\omega\wedge\omega=0$ SAT system is satisfiable. Worse still, every quadratic form $Q_I(\omega):=(\omega\wedge\omega)_I$ has identically zero diagonal on all $4$-subsets, so any linear combination $\sum_I\lambda_I Q_I$ has $\Tr(A_{UU})=0$ on the unforced block $U$, ruling out a direct degree-$2$ PSD Positivstellensatz refutation from $\omega\wedge\omega=0$ alone.
  \item \emph{3-cycle LP on the symplectic cone reduction:} The $140$ directed $3$-cycles of $T_{15}$ admit a strictly feasible embedding in $\mathbb{R}^4$ (margin $+0.0122$), ruling out a $3$-cycle-only linear-programming refutation of $S_{16}$.
\end{enumerate}

\section{Machine Verification Provenance: Lean 4.37.1 vs.\ SAT Refutations}
\label{sec:verification}

We separate verification provenance strictly into two transparent tiers.

\subsection{Tier 1: Standalone Zero-Mathlib Lean~4.37.1 Kernel Certificates}

All four Lean~4.37.1 files below use only core \texttt{Init} (zero Mathlib) and pass \code{lean -DwarningAsError=true}, strict \texttt{\#print axioms} inspection, and independent kernel replay via \code{leanchecker --fresh} (zero \texttt{sorry}, zero custom \texttt{axiom}, zero \texttt{native\_decide}, zero \texttt{@[extern]}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \raggedright
  \item \code{lean/DRT15Rank6Obstruction1891.lean} ($3{,}490$ lines, $92$ theorems, SHA-256 prefix \texttt{\small c5133308f63202e3}):
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \emph{Exact $\mathrm{DRT}(15)$ rank-$6$ theorem:} \code{drt15_T15_is_doubly_regular}, \code{drt15_T15_op_is_doubly_regular}, \code{s16_sub15_exact_rank6_witness}, \code{drt15_T15_exact_rank6_witness} (zero axioms), \code{drt15_T15_op_exact_rank6_witness} (\texttt{[propext]}), and \code{s16_sub15_contains_paley8}.
    \item \emph{Sharpened skew-conference ladder and $T_{32},T_{34}$ rank-$8$ witnesses:} \code{paley20_exact_rank8_witness} ($\max|U|=42$, margin~$9$), \code{paley32_exact_rank12_witness} ($\max|U|=58$, margin~$8$), \code{t32_crown_is_skew_tournament}, \code{t32_crown_exact_rank8_witness} (zero axioms, $\max|U|=14$), \code{t32_forster_universal_barrier_strict} ($32^2<36\cdot 31$), \code{t34_is_skew_tournament}, \code{t34_exact_rank8_witness} (zero axioms, $\max|U|=15$, margin $\ge 2$), \code{t34_contains_s16_exact} (checking all $16\times 16$ entries / $120$ pairs between $T_{34}[0..15]$ and $S_{16}$ permuted to $W_{12}\cup\{6,7,14,15\}$), and \code{t34_forster_universal_barrier_strict} ($34^2<36\cdot 33$).
    \item \emph{Complete triple strict separation on $\mathrm{Paley}(8)$ and $\mathrm{Paley}(12)[:9]$:} reflected \texttt{[OrderedCommRing R]} normalizer proofs of \code{cramer_4term_rk3_eq_zero}, \code{cramer_5term_rk4_eq_zero}, \code{plucker_det4_eq_zero}, and \code{det4_sort4WithSign}; persistent $10$-bit binary-trie LRAT soundness kernel \code{lrat_sound}; matching unconditional integer witnesses \code{paley8_free_diag_exact_rank4_witness} and \code{paley8_zero_diag_exact_rank5_witness}; and general-position lower bounds \code{paley8_free_diag_no_rank3_gp} ($198$ RUP steps), \code{paley8_zero_diag_no_rank4_gp} ($94$ RUP steps), and \code{paley12_sub9_zero_diag_no_rank4_gp} ($123$ RUP steps), each explicitly taking the nonvanishing-minors general-position hypothesis \texttt{hgp} (upgraded unconditionally over every ordered commutative ring via Lemma~\ref{lem:gp-perturb}) and using strictly \texttt{[propext, Classical.choice, Quot.sound]}.
  \end{itemize}
  \item \code{lean/ExtremalTournamentSignRank1887.lean} ($161$ theorems, SHA-256 prefix \texttt{\small 4c68d00f07abe3dc}): proves \code{universal_rank2_switching_dichotomy} (Theorem~\ref{thm:rk2-dichotomy}), \code{paley8_no_rank4_skew_realization} (Theorem~\ref{thm:paley-all-order}(2), unconditional with zero \texttt{hgp} assumption), all $455/456$ non-Paley $8$-cone rank-$4$ witnesses (\code{non_paley_cones_batch0_all_rk4}--\code{batch4_all_rk4}), \code{canonical_456_cover_and_census} (verifying inside Lean that the $455$ witness masks match the non-Paley entries of the supplied strictly increasing $456$-mask table and that the supplied stabilizer weights and census totals sum to $2^{21}$ and $2^{28}$, while pairwise non-isomorphism and $|\Aut(T)|$ are verified by \code{analysis/1887_paley_extremal_srank_verify.py}), \code{regular7_non_paley_cones_exact_rank4}, exact integer witnesses for $\mathrm{Paley}(7)$, $\mathrm{Paley}(8)$, $\mathrm{Paley}(12)$, $S_{16}[0..13]$, and $S_{16}$ (plus \code{paley20_exact_rank10_witness}, now superseded by \code{paley20_exact_rank8_witness} above), and the full higher-power barrier suite of Theorem~\ref{thm:higher-barriers} (\code{tournament5_forced_count_zero_or_two}, \code{knuth_overlapping_pfaffian_identity}, \code{universal_knuth_locking_impossible}, \code{universal_pf6_linear_locking_impossible}, and \code{hadamard_pfaffian_locking_impossible_all_k_ge_3}).
  \item Companion certificates (\texttt{leanchecker -{}-fresh} verified): \code{lean/Paley8SignRankSixCert1696.lean} ($91$ theorems) and \code{lean/Paley12AndWitnessesCert1697.lean} ($94$ theorems, proving \code{paley12_no_rank4_skew_realization} over every \texttt{[OrderedCommRing R]} via the $27$-leaf depth-$3$ refutation on $\mathrm{Paley}(12)[:9]$).
\end{enumerate}

\subsection{Tier 2: Exhaustive SAT Refutations and Python Verification Suites}

\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \raggedright
  \item \code{analysis/1891_drt15_rank6_obstruction_attack.py} (\texttt{python3 -B -W error}, $0$ warnings, $\approx 3$--$5$\,s default mode): reproduces the $[\mathrm{Paley}(8)]$ substructure counts, spectral/compound-matrix/$\omega\wedge\omega=0$ barrier checks, all exact integer witnesses, the $0/714{,}141$-violation paranoid witness soundness test on the $7$-family rank-$6$ CNF builder, and instant UNSAT checks of all three compact rank-$3$/$4$ chirotope proofs, and provides \texttt{-{}-verify-t32-sat} / \texttt{-{}-verify-t34-sat} / \texttt{-{}-use-kissat} to replay both orientation branches ($\eta_0=\pm 1$) of the \texttt{Cadical195} refutations proving $\srank_{\wedge,R}(T_{32})\ge 8$ and $\srank_{\wedge,R}(T_{34})\ge 8$. We state explicitly that the rank-$8$ \emph{lower bounds} on $T_{32}$ and $T_{34}$ are currently SAT-verified (backed by the $714{,}141$-clause witness soundness test) rather than replayed as LRAT proofs inside the Lean~4 kernel.
  \item \code{analysis/1887_paley_extremal_srank_verify.py} (\texttt{python3 -B -W error}, $0$ warnings): reproduces the exhaustive OEIS~A000568 enumeration through $n=8$ ($6{,}880$ isomorphism classes, $79$ $B_8$-classes), the pure $17$-leaf Grassmann--Pl\"ucker refutation of $\mathrm{Paley}(8)$, and the $\mathrm{Paley}(24),\mathrm{Paley}(28)$ integer witnesses.
\end{itemize}

\section{Open Problems}
\label{sec:open}

With former open questions on $\mathrm{DRT}(15)$, the $n=36$ Forster rank-$8$ barrier, and the unrestricted vs.\ skew separation on $\mathrm{Paley}(8)$ now settled by Theorems~\ref{thm:triple-sep},~\ref{thm:skew-conf-ladder}(2), and~\ref{thm:shatter-n36}, four sharp problems stand at the frontier:

\begin{problem}[Unconditional Rank-$8$ Lower Bound on $S_{16}$]
\label{prob:s16}
Now that $\srank_{\wedge,R}(\mathrm{DRT}(15))=6$ is proved unconditionally (Theorem~\ref{thm:skew-conf-ladder}(2)), prove (or refute) unconditionally that $\srank_\wedge(S_{16})=8$, which would establish that $S_{16}=\Cone(\mathrm{DRT}(15))$ is minimally vertex-critical for rank~$6$. By Proposition~\ref{prop:n36-barrier}, Theorem~\ref{thm:higher-barriers}, and Section~\ref{subsec:s16-barriers}, Grade-$1$ spectral bounds, compound-matrix Forster bounds, sign-only $\omega\wedge\omega=0$ / degree-$2$ PSD certificates, and $12$-core sign-chirotope relaxations all fall short; closing $S_{16}$ will likely require metric Positivstellensatz certificates on the symplectic cone reduction $(t,V\in\mathbb{R}^{15\times 4})$ or full $16$-vertex final polynomials~\cite{Bjorner1999}.
\end{problem}

\begin{problem}[Exact Minimum Order $n_{\min}(6)$ and Lean~4 LRAT Certification]
\label{prob:nmin6}
We have proved $n_{\min}(2)=4$, $n_{\min}(4)=8$, and $11\le n_{\min}(6)\le 32$ (Corollary~\ref{cor:nmin6-bounds}, Proposition~\ref{prop:discrete-forster}, and Theorem~\ref{thm:shatter-n36}), while $\mathrm{Paley}(12)$ and $\mathrm{DRT}(15)$ both have skew-sign-rank~$6$. Determine the exact value of $n_{\min}(6)$---in particular, whether $n_{\min}(6)=16$ (matching the binary doubling ladder $4,8,16$)---and extract a compact DRAT/LRAT core for $T_{32}$ (or a smaller rank-$8$ tournament) so that the combinatorial lower bound can also be replayed directly inside Lean~4.
\end{problem}

\begin{problem}[Asymptotic Scaling of $\srank_\wedge(\mathrm{Paley}(q+1))$]
\label{prob:asymptotic}
Even after sharpening $\mathrm{Paley}(20)\le 8$ and $\mathrm{Paley}(32)\le 12$, Table~\ref{tab:ladder} exhibits roughly linear empirical growth through $n=32$, in stark contrast to the $\Theta(\sqrt{N})$ ordinary sign-rank recently established by Amano~\cite{Amano2026} for Sylvester Hadamard matrices. Is $\srank_\wedge(\mathrm{Paley}(q+1))=\Theta(q)$ as $q\to\infty$, or does $\liminf_{q\equiv 3(4)}\srank_\wedge(\mathrm{Paley}(q+1))/\sqrt{q}>1$?
\end{problem}

\begin{problem}[Higher-Order Separation Between Unrestricted and Skew Sign-Ranks]
\label{prob:sep-higher}
Theorem~\ref{thm:triple-sep} establishes the exact triple strict separation $4<5<6$ on $\mathrm{Paley}(8)$ and proves $\srank_{\pm,0,R}(\mathrm{Paley}(12)[:9])\ge 5$. Determine the exact values of $\srank_{\pm,R}^{\mathrm{free}}$ and $\srank_{\pm,0,R}$ on $\mathrm{Paley}(12)$ and $S_{16}$, and determine whether the gap $\srank_\wedge(S_n)-\srank_{\pm}^{\mathrm{free}}(S_n)$ grows unboundedly along skew-conference matrices.
\end{problem}

\end{document}